\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftrailerid
  \pdftrailerid{<\pdfmdfivesum file {main.tex}><\pdfmdfivesum file {main.tex}>}
\fi
\usepackage[hmargin=1.15in,vmargin=1.04in]{geometry}
\usepackage{amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{19,67,103}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Prescribing Two-Primary Tate-Shafarevich Groups with One Varying Prime},pdfauthor={Roy van Rijn}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\F}{\mathbb F_2}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathcal P}
\newcommand{\Sel}{\operatorname{Sel}}

\newcommand{\Fr}{\mathrm{Fr}}
\newcommand{\nr}{\operatorname{nrd}}

\newcommand{\Sha}{\operatorname{Sha}}
\newcommand{\Gal}{\operatorname{Gal}}

\numberwithin{equation}{section}
\title[Two-primary groups with one varying prime]{Prescribing Two-Primary Tate--Shafarevich Groups with One Varying Prime}
\author{Roy van Rijn}
\begin{document}
\raggedbottom
\begin{abstract}
For an elliptic curve of conductor 431 we prescribe the full
two-primary Tate--Shafarevich groups of several rank-zero twists
by varying one common prime. Fix a height $H$ and the number
of pairs of equal cyclic factors on each twist. One choice of
auxiliary primes realizes every assignment of orders $2^r$,
$1\le r\le H$, to those pairs. Each assignment occurs with positive upper prime
density. The proof preserves marked Selmer groups over auxiliary
fields and lowers the pairing index by an isogeny.
The first pairings also realize the uniform law on any binary
affine code without constant coordinates.
On a specified four-prime row the first pairing is balanced.
Given two nonadjacent primes in the
Selmer graph, all but at most two admissible third primes give
infinitely many twists with group $(\mathbb Z/4\mathbb Z)^2$.
For an individual triple we express the second pairing by quadratic
residue symbols in degree 96. A short character sum conjecture
then gives relative density $1/4$ on the prescribed row.
\end{abstract}
\maketitle

\section{One prime for several groups}

How much of a Tate--Shafarevich group can we specify before
choosing the last prime of a quadratic twist? Consider the curve
\[
 E\colon y^2+xy+y=x^3-x^2-9x-8,\qquad \Delta_E=-431.
\]
Write $E_D$ for its twist by $D$ and $\Sha_D$ for
$\Sha(E_D/\Q)[2^\infty]$. Throughout, density among primes means
natural density with denominator $\pi(X)$, and upper density uses
the limsup of the same quotient. A relative density uses the count
in the indicated prime set instead.

\begin{theorem}\label{main}
Fix $H\ge 1$ and nonnegative integers $m_1,\ldots,m_k$.
There are pairwise coprime products $d_i$ of $2m_i$ distinct
primes and a common product $P$ of $2H-1$ further distinct primes,
all $1\bmod 4$, with the following property.
For every assignment $1\le r_{ih}\le H$ a set of primes
$q\equiv3\bmod4$ of positive upper density gives, for every $i$,
\[
 \operatorname{rank} E_{-d_iPq}(\Q)=0,\qquad
 \Sha_{-d_iPq}\simeq
 \bigoplus_{h=1}^{m_i}(\Z/2^{r_{ih}}\Z)^2 .
\]
All prime factors used have Legendre symbol $-1$ modulo $431$.
\end{theorem}

For example, take $H=2$ and $m_1=m_2=1$. We fix the seven
primes dividing $d_1d_2P$ once. With those choices each of
the four possible assignments of exponents two and four occurs
infinitely often, including the two assignments with different
groups. Theorem~\ref{history} also allows overlapping supports.
It approximates a distribution on whole sequences of pairings
along common cutoffs. The preparation depends on the height.
There is no assertion of an unbounded exponent for a single
choice of the fixed primes.

There is a different way to couple the twists. In
Section~\ref{bridge} the first pairings can satisfy any prescribed
binary linear checks, including a prescribed right hand side,
provided no coordinate is constant. For example, on a single
row of primes we obtain three bits $A,B,A+B$. Replacing one
fixed prime changes the parity check from even to odd.

\subsection{The four-factor question}
Consider $D=-13\cdot137\cdot181\cdot q$.
We select $q$ by three local tests on two-torsion classes.
In graph terminology $q$ meets just $181$ among the three
vertices. The two-Selmer group is then a fixed plane.
Write $r$ for the first index at which its successive
Cassels--Tate pairing is nonzero, allowing infinity. At finite
$r$ the group is $(\Z/2^r\Z)^2$ and the rank is zero.
If the entry on the surviving plane is a fair bit at each step given the earlier zeros, we obtain the prediction
\[
              \Pr(r=j)=2^{-j}\qquad(j\ge1)
\]
relative to this row. The first equality holds unconditionally.
For the next one we obtain two different results.
\begin{itemize}
\item Keep $13,137$ and replace $181$ by an admissible third prime
$p$. With at most one exception in each of two types, both
$r=2$ and $r>2$ have relative upper density at least $1/64$
(Theorem~\ref{exception}). At least two of $73,181,193$ work.
\item Keep even the third prime. Theorem~\ref{symbol} expresses
the individual second sign by a product of residue symbols.
Under the short character sum hypothesis $C_{1728}$ this gives
$\Pr(r=2)=1/4$ (Theorem~\ref{balance}).
Theorem~\ref{alternative} quantifies how many large character sums
would obstruct the predicted proportions even along a subsequence.
\end{itemize}
The unconditional infinitude of $r=2$ for the particular choice
$181$ remains open here.

\subsection{Why the last prime can suffice}
A transposition on two-torsion has a fixed line. Consequently
a new prime can contribute a new Selmer class. We put the new
primes in pairs, with one edge inside each pair. The two new
ramification coordinates then eliminate one another. The old
classes vanish locally at the moving prime, which permits a
first-pairing calculation using only their Frobenius values and
a primitive of a cup product.

Higher pairings involve lifts which themselves vary with the
prime. To avoid fixing those lifts we compare two choices for
an earlier prime. A sum and difference isogeny expresses the
sum of two pairing entries as a single entry one level lower
on a Weil restriction. Its Selmer group can be larger.
Lemma~\ref{edge} makes all later choices preserve that larger
space as well. After repeated comparisons a commutator changes
the desired sign and fixes every selection condition. The
weighted estimate of Lemma~\ref{cancel} is what lets us finally
fix every choice except $q$.

With four factors there is no spare pair. Comparing two third
primes now leaves a kernel containing a class depending on $q$.
Two tests on fixed classes suffice to remove it on a positive
fraction of comparisons. These give products of signs. To
recover a single sign we instead compare $q$ to a reference prime
in a ray class. A correction at $q$ cancels by reciprocity,
while conjugate inertia reverses one of the two residue symbols.

\subsection{Relation to previous work}
Smith's distribution theorem \cite[Assumption 1.1 and Theorem 1.5]{Smith}
gives successive alternating-matrix laws over integer twists.
The irreducible two-torsion here fits his first case. A family
with just one prime varying has density zero in that average.
Kim and Yu \cite[Theorem 2]{KY} increase two-Selmer dimension by
$2n+2$ and first pairing rank by at least $2n$ over number fields.
Here the task includes the successive radicals and the complete
group, simultaneously on several twists.
Morgan \cite[Proposition 3.3 and Theorem 5.8]{Morgan}
compares and prescribes first pairings. His comparison uses
fixed-point-free action at the new primes. We replace this local
hypothesis by vanishing of the classes being compared.

We use the author's prime graph and first pairing calculation
from \cite[\S\S6,8]{Codes}. The comparison over fields and the
averaging argument develop \cite[Vol.~IV, Theorems G and H]{Book},
where three-cycles have zero local cohomology. The last part
adapts the octic spin calculation and analytic estimates of
\cite[Vol.~IV, \S8]{Book} to a different permutation action.
We give the arguments here, including the estimates needed in the
nonnormal field. The construction of the groups uses no comparison
with special values of $L$-functions. Section~\ref{data} treats
the separate numerical evidence.
\section{The graph and the successive pairings}\label{base}
Put $V=E[2]$. We use additive Weil pairings, and work over
$\F$ unless otherwise specified. Put
\[
 \PP_i=\{p\text{ prime}:p\equiv i\bmod4,\ (p/431)=-1\},
 \quad i=1,3,\qquad \PP=\PP_1\cup\PP_3.
\]
The two-division field has group $S_3$ and sign field
$\Q(\sqrt{-431})$ by the cubic below. Thus every prime in $\PP$
acts by a transposition.

\subsection{Base vanishing}
We give an elementary descent to fix the initial Selmer structure.
Let $K=\Q(t)$ with $t^3-t-8=0$ and $\alpha=(3t^2+7t)/8$.
The cubic of $t$ is irreducible modulo three. The lattice with
basis $1,t,(t^2-t)/2$ is an order of squarefree discriminant
$-431$, hence maximal. The Minkowski bound is less than six,
and three and five are inert. The three primes above two are
principal, generated respectively in some order by
\[
       t-2,\qquad (t^2-t-2)/2,\qquad (t^2-3t+2)/2.
\]
Each generator has norm two, and the roots modulo $32$ below
distinguish their valuations. Thus the class number is one.

Completing the square gives $Y^2=g(x)$ with
$g=x^3-3x^2/4-17x/2-31/4$ and $g(\alpha)=0$.
The permutation module on the roots splits into constants and
$V$. In the usual cubic descent $H^1(\Q,V)$ consists of square
classes in $K$ with square norm, and the Kummer map is $x-\alpha$
by the functions with divisors twice a two-torsion point minus
twice the origin. At good odd primes the condition is unramified.
At 431 the linear and ramified quadratic factors have distinct
residual roots and both residue degrees are one. For integral $x$
only one factor can have positive valuation, which is then even
by the norm. Negative valuations are even by the monic equation.
The assertion extends by continuity at the roots.

At two order the roots by $24,13,27\bmod32$. The abscissae
$0,2,6$ give local points. Substitution gives valuations
$(0,-2,0)$ in each case and odd parts modulo eight
\[
                (7,5,3),\quad (1,5,5),\quad (5,5,1).
\]
Their eight products exhaust the image of size $2|E[2](\Q_2)|$.
Every class therefore has even valuations and second odd part
$1\bmod4$. Globally we are reduced to units of norm one modulo
squares. The unit rank is one and $-1$ has norm $-1$. The unit
$13-6t$ has norm one and residues $(5,7,3)$, so represents the
unique nontrivial possibility and fails the test. This proves
$\Sel_2(E)=0$.

\subsection{Ramification coordinates}
Write $p^*=(-1/p)p$. For $U\subset\PP$ finite, the twist by
$D=\prod_{p\in U}p^*$ has unchanged conditions off $U$ by
\cite[Lemma 2.10]{MR}. At two it is unramified with good reduction.
At 431 it is unramified with multiplicative reduction of
discriminant valuation one. At infinity $H^1(\mathbb R,V)=0$.
For $p\in\PP$ the local space $H^1(\Q_p,V)$ has dimension two.
The unramified Kummer line $L_p$ identifies with
$V/(\Fr_p-1)V$. A ramified twist gives a transverse line $M_p$
by \cite[Lemma 2.11]{MR}. By \cite[Lemmas 5.2 and 5.4]{KMR}
both are totally singular for the same nondegenerate quadratic
plane. Their generators pair to one, so the sum of those generators
is nonsingular. Thus $M_p$ is unique, independently of the unit
part of the twisting parameter.

Switch the sole local condition at $p$ from $L_p$ to $M_p$.
The resulting Selmer group injects into $M_p$ by base vanishing.
Its dimension is odd by \cite[Theorem 3.9]{KMR}, since the distance
of the two Lagrangian conditions is one. Call its unique nonzero
class $a_p$. It is ramified at $p$ and unramified at every other
odd good prime. For any finite $U$ these classes for $p\in U$
are independent, and they span the group relaxed at $U$. Indeed
subtracting them to kill each ramification leaves a base class.

Use the unique nonzero generators in $L_r\oplus M_r$ and write
\[
 \operatorname{loc}_r a_p=(A_{rp},\mathbf1_{r=p}).
\]
The diagonal of $A$ is zero. Reciprocity for the local pairings
of $a_p,a_r$ leaves only the terms at $p,r$, since elsewhere
both lie in the same Kummer subspace. Thus $A_{pr}=A_{rp}$.
Thus we have a simple graph on $\PP$ with adjacency matrix $A$.
The local equations in the ramification coordinates give
\begin{equation}\label{kernel}
              \Sel_2(E_D)=\ker A[U].
\end{equation}
We identify vectors with their linear combinations of the $a_p$.
A row on a finite set $F$ means $(A_{vq})_{v\in F}$.

\subsection{Joint evaluation}\label{joint}
For any finite-dimensional $U'\subset H^1(\mathbb Q,V)$, evaluation
of cocycles on the subgroup fixing $V$ fills
$\operatorname{Hom}(U',V)$. Indeed $H^1(S_3,V)=0$ by the normal
subgroup of order three with zero invariants. A proper joint image
would be a proper submodule of a sum of simple copies of $V$,
annihilated by a nonzero combination of coordinates since
$\operatorname{End}_{S_3}V=\mathbb F_2$. Inflation-restriction
excludes this. The same image occurs on further fixing any finite abelian
extension of $\mathbb Q$, since the module has no trivial quotient.
In particular at a fixed transposition the values of the
independent $a_v$ on Frobenius can be prescribed arbitrarily,
also after compatible congruences. Passing to the one-dimensional
coinvariants and applying Chebotarev gives all rows with equal
relative natural densities $2^{-|F|}$ in either $\PP_i$,
also within each compatible reduced progression. The tests are
conjugacy invariant because they concern vanishing of local classes.
In particular arbitrarily large independent sets exist in $\PP_1$.

\subsection{The lifting rule}
For a principally polarized abelian variety $B$ used below write
$D_j=\operatorname{Sel}_{2^j}(B/\mathbb Q)$, $D_0=0$ and
$F_j=2^{j-1}D_j\subset D_1$. Each $B$ has a rational theta divisor
and no rational two-torsion, as verified in Section~\ref{keep}. For $x,y\in F_j$
lift to $x_j,y_j\in D_j$.
A rational divisor representing the polarization makes the
Cassels--Tate pairing alternating by
\cite[Corollary 7]{PS},
since its obstruction class is zero. Use the alternating form
\[
 C_j(x,y)=\langle x_j,y\rangle_{\rm CT}
     =2^{j-1}\langle x_j,y_j\rangle_{\rm CT}
       \ \in \tfrac12\mathbb Z/\mathbb Z\simeq\mathbb F_2
\]
on the images in $\Sha$. We recall the lifting rule of \cite[Vol.~IV]{Book}.
In the exact sequence with middle term $B[2^j]$,
kernel $B[2^i]$ and quotient $B[2^{j-i}]$, the quotient has no
rational invariants. Thus torsion inclusions induce injections on
$H^1$. Multiplication by $2^i$ on the middle term factors as the
quotient map followed by such an inclusion. Local Kummer membership
is vanishing in $H^1(\mathbb Q_v,B)$, unchanged under inclusion,
so $D_i=D_j[2^i]$ for $i\le j$.
By \cite[Theorem 1.3 and Example 1.4]{MS}
the pairing of $D_{j-1}$ against $D_1$ has right kernel $F_j$.
This proves independence of lifts. The image of $D_{j-1}$ in $D_1^\vee$ is the
whole annihilator of $F_j$. Thus a lift pairing trivially with $F_j$
can be corrected to pair trivially with $D_1$, precisely the condition
for a lift to $D_{j+1}$ by the same theorem. Consequently
\begin{equation}
 F_{j+1}=\operatorname{rad} C_j . \label{A2}
\end{equation}
For $j=1$ the preliminary kernel statement just says that $D_0=0$
annihilates $F_1=D_1$.
Rational points modulo two lift at every step. If $F_{H+1}=0$, rank
is zero, and Kummer identifies $D_H$ with the full two-primary
$\operatorname{Sha}$ since a class of order $2^{H+1}$ would survive in $F_{H+1}$.
The number of cyclic factors of order $2^j$ is then
$\dim F_j-\dim F_{j+1}$.

In dimension two each $C_j$ on the surviving plane is zero or
nondegenerate. A first nonzero form at step $r$ gives exactly
\begin{equation}\label{A3}
 \operatorname{rank}=0,\qquad \Sha[2^\infty]\simeq(\Z/2^r\Z)^2.
\end{equation}
Conversely this group already exhausts the two dimensions modulo
two, forcing rank zero and first nonzero form at $r$. Write
$r=\infty$ if every form on the plane vanishes.

\section{Variation of the first pairing}\label{row}
\begin{theorem}\label{first}
Fix a finite pool $F\subset\mathcal P_1$ and a row $z$ on $F$.
Take odd subsets $T_i\subseteq F$ such that $z$ is nonzero as a
functional on each $\ker A[T_i]$. Put
\[
 S_i=\ker A[T_i]\cap z^\perp,\qquad
 U_0=\sum_i S_i,\qquad L=\sum_i\bigwedge^2 S_i\subseteq\bigwedge^2 U_0 .
\]
For $q\in\mathcal P_3$ with row $z$, the two-Selmer spaces on
$E_{-n_i}$, where $n_i=q\prod T_i$, are exactly $S_i$, with zero
coordinate at $q$.
Within any compatible reduced progression fixing the residues
modulo $8\cdot431\prod F$, their first forms are uniform in relative natural density on the
translate, from any reference prime in this refined row, of the restrictions
of $L^\vee$. The assertion discards primes dividing the modulus.
If
\begin{equation}
 \bigoplus_i\bigwedge^2 S_i\longrightarrow
                        \bigwedge^2 U_0\quad\text{is injective}, \label{A4}
\end{equation}
the forms are independent uniform alternating forms in the row,
also without refinement. In particular for planes satisfying \eqref{A4}
their pairing bits are independent and fair.
\end{theorem}
Indeed the bordered kernel equations are $A[T_i]x+tz=0$ and
$z^\top x=0$, restricting $z$ to $T_i$. Pairing the first with
a kernel vector detecting $z$ forces $t=0$. Thus every remaining
class is locally zero at $q$. The row itself has relative density
$2^{-|F|}$ in $\mathcal P_3$ even in the indicated progressions.

In particular take any finite $F_0\subset\mathcal P_1$, adjoin a
vertex $p\in\mathcal P_1$ with no edges to $F_0$, and require $q$ to
meet just $p$. For even $I_i\subseteq F_0$ take $T_i=I_i\cup\{p\}$.
Then $S_i=\ker A[I_i]$. For every nonedge $\{a,b\}$ the wedge is
$a_a\wedge a_b$, a different basis wedge for each pair, even when
vertices are shared. This proves the claimed independence once the
variation assertion is shown. One can use any number $2s\ge4$ of factors in \eqref{A3}
at $r=1$ by adjoining $s-2$ disjoint isolated edges to a nonedge
before adjoining $p,q$. For a nonedge with only two primes, the
moving vertex itself contributes a class and this argument does
not apply.
\subsection{The local comparison}

We give the argument in a form that also applies to the auxiliary
varieties in Section~\ref{keep}. Compare the twists for two different primes
$q,q_0$ in a refined row. The relative character $\chi$ is that of
$q q_0$. It is locally trivial at $2,\infty,431$ and the old vertices.
In general let $W=B[2]$ be the common marked module and $e$ its
pairing. Assume the varieties have good reduction outside the old
places and $q,q_0$, that $W$ is unramified at $q,q_0$, and that
the two common classes $x,y$ are zero locally at \emph{both} primes.
Take representatives unramified outside the old places. Such
representatives exist here since at unramified places the inertia
values of a cocycle are independent of its representative.

Choose a continuous primitive
\[
 d\gamma_{xy}(g,h)=e(x(g),g y(h)).
\]
Local Kummer isotropy on one twist and Brauer reciprocity give
existence. We may make it unramified outside the old places.
At any further odd prime the restriction to inertia is a character,
and if nontrivial we subtract the character of the square root of
that prime. Only finitely many adjustments are needed. Vanishing
on inertia gives descent there by the coboundary equation.
For $\sigma$ at either new prime define
\begin{equation}
 \psi_{xy}(\sigma)=\gamma_{xy}(\sigma)+e(P,y(\sigma)),\qquad
                    (\sigma-1)P=x(\sigma). \label{A5}
\end{equation}
This is independent of $P$ since $y(\sigma)$ too is in
$(\sigma-1)W$. We claim
\begin{equation}
 (C_1(q)+C_1(q_0))(x,y)
       =\psi_{xy}(\operatorname{Fr}_q)+\psi_{xy}(\operatorname{Fr}_{q_0}).
 \label{A6}
\end{equation}
Morgan \cite[Proposition 3.3]{Morgan} assumes no fixed vectors at new ramified primes, which fails here.
We adapt its proof, equations (3.5)--(3.6). By
\cite[\S8.2, (8.4)]{MSt}
the sum on the common Selmer classes is the pairing for the
diagonal and sum sequence
\[
  0\longrightarrow W\longrightarrow
     \operatorname{Ind}_{\mathbb Q(\sqrt{q q_0})}^{\mathbb Q}W
     \longrightarrow W\longrightarrow0
\]
with respectively the sum, induced Kummer and intersection local
conditions. This comparison allows bad reduction at $q_0$.
In the two geometric coordinates use the global cochain lift
$f=(x,0)$. Its differential is the diagonal of $\chi\cup x$.
Thus $\chi\cup\gamma_{xy}$ supplies the correction cochain for
the Cassels--Tate formula. Use $f$ locally where $\chi$ splits.
At all remaining good odd unramified places lift the Frobenius
value of $x$ through the sum map to define an unramified cocycle
$f_v$. This satisfies the induced Kummer condition. The entire
local two-cocycle factors through the residue group and has zero
invariant. The global cochain $f$ itself need not be a cocycle there. At $v=q,q_0$ choose
$P$ with $x=dP$ locally and use $d(P,0)$. This lift has zero
class, hence always satisfies the local condition. Its difference
from $f$ is the diagonal of $\chi\cup P$. The local term is
\[
     \operatorname{inv}_v\big(\chi\cup(\gamma_{xy}+e(P,y))\big).
\]
The inner character is unramified, since its differential vanishes
and all three inputs are unramified. Pairing it with the ramified
quadratic character gives its Frobenius bit. This proves \eqref{A6}.
In particular no choice of inverse of $\sigma-1$ is needed.

The evaluations factor through a finite Galois quotient by continuity.
On the stated locus \eqref{A5} is a class function. For a conjugate
$g\sigma g^{-1}$ take $gP+x(g)$ in place of $P$. The cocycle
identity gives the required equation for this vector. Writing
$\tau=g\sigma g^{-1}$, the change in $\gamma$ is
\[
 e(x(g),g y(\sigma))+e(x(g),(1+\tau)y(g))
                   +e(g x(\sigma),\tau y(g)).
\]
Expanding the change in the second term of \eqref{A5} gives the same
expression since $g x(\sigma)=(1+\tau)gP$.

\subsection{Relations and uniformity}

For Theorem~\ref{first} choose a common linear section to cocycles on $U_0$.
For any relation $\sum x_i\wedge y_i=0$ on pairs from the individual
spaces, $\sum x_i\otimes y_i$ is a sum of squares $w\otimes w$.
On $V$ the invariant quadratic form $Q$ equal to one away from
zero polarizes to $e$. A primitive for a square is $Q(w(g))$.
Every class in $U_0$ is locally zero at both new primes. Take
linear choices of $P$ there. Then $e(P,w(\sigma))=Q(w(\sigma))$
by invariance. The sums of the two sets of primitives differ
by a quadratic character unramified outside the old places.
Its two Frobenius values agree by the refinement. This proves all
the asserted relations in \eqref{A6}. No cup product between unrelated
spaces has been assumed to vanish.
Choose $h,h'$ fixing $V$ with evaluations $x\mapsto\alpha(x)v$,
$x\mapsto\alpha'(x)v'$ on $U_0$, where $e(v,v')=1$.
Their commutator kills every $V$-cocycle and every abelian label.
On the subgroup fixing the module the cocycles are additive, so
the coboundary equation gives
\[
 \gamma_{xy}([h,h'])=e(x(h),y(h'))+e(x(h'),y(h)).
\]
Multiplying Frobenius by this commutator fixes the row and
congruences and adds $(\alpha\wedge\alpha')(x\wedge y)$ to \eqref{A5}.
These translations span $L^\vee$ by restriction from $\bigwedge^2 U_0$. On a common finite quotient
the multiplication is a bijection of elements. Both the conditions
and the outputs are conjugacy invariant, so Chebotarev gives equal
densities for all translates. This proves Theorem~\ref{first}.
The commutator is the one in \cite[Vol.~IV, Theorem G]{Book}.
\par
We record a variant for later use. If the moving prime is in
either $\PP_i$ and we keep just a fixed subspace of old classes
which are Selmer and locally zero there throughout a row, their
restricted first form is uniform on all alternating forms.
Indeed the comparison only uses those classes. A ratio of signed
parameters is again represented by $qq_0$. The translations work
also when other old row entries are prescribed. This conclusion
does not require the classes to exhaust the new Selmer group.

\subsection{Binary codes in the first pairing}\label{bridge}
We apply the dependent case of Theorem~\ref{first}. On a
two-Selmer plane let its bit be the first pairing on any basis.
Changing basis has determinant one. By \eqref{A2}--\eqref{A3}
a one gives rank zero and $\Sha_D\simeq(\Z/2\Z)^2$.
A zero means that the entire plane lifts to four-Selmer.
It does not specify the next pairing.

Write a binary linear code by its generator columns as
\[
 C=\{(\ell(u_j))_{j=1}^n:\ell\in W^\vee\},\qquad W=\F^h.
\]
We allow repeated columns and rank less than $h$. First omit
zero columns. They may be restored as literal zeros, or as
diagonal evaluations of an alternating form. For a plane satisfying
Theorem~\ref{first}, its bit is fair on each refined row and
cannot supply a constant coordinate.

\paragraph{Starting with any universal graph.}
Suppose an old pool has a linear injection $u\mapsto w(u)$ of
$W$ into its vertex space. For each nonzero column choose an odd
subset $R_j$ whose kernel, extended by zeros, is $\langle w(u_j)\rangle$,
as in \cite[\S2]{Codes}. Adjoin two isolated vertices $x,p$
and require $q$ to meet just $p$ in the enlarged pool. Here
and below we also write a vertex for its marked class.
On the twist by the negative product of $q,x,p$ and the primes
in $R_j$, the edge $p,q$ leaves the plane
$\langle x,w(u_j)\rangle$. In any compatible progression
as in Theorem~\ref{first}, and for any reference prime $q_0$
in the same refined row, the plane word $b(q)$ satisfies
\[
                  b(q)+b(q_0)\ \sim\ \mathrm{Unif}(C).
\]
Indeed $u\mapsto x\wedge w(u)$ is linear and injective since $x$
is new. Its values have precisely the relations of the columns.
Every functional on their span extends to the exterior square,
so Theorem~\ref{first} gives the stated law by duality.
Throughout this subsection a law means relative natural density.
Only the uncorrected bits have the direct group interpretation.

We can also prescribe the translate. This extends the construction
of \cite[\S8]{Codes}, where the auxiliary primes preserve a common
pairing. Here we may require a specified change in that pairing.

\begin{theorem}[Prescribed affine words]\label{affine}
For $h\ge2$ let $\mathcal L\subset W^\vee\setminus\{0\}$ meet
every hyperplane in a spanning set. One may take all nonzero forms.
There is a pool of $h+2+2|\mathcal L|$ fixed primes in $\PP_1$,
including $x,p$, chosen before the code, its length or the shift.
For any columns $u_j\ne0$ and $t\in\F^n$ one can select twists
using $2h+2$ factors each, including the same $q\in\PP_3$.
Repeated pairs $(u_j,t_j)$ may reuse a twist.
For every row $z$ with $(z(x),z(p))\ne(0,0)$ the two-Selmer
spaces are planes and their bits are uniform on
\[
                         C+z(p)t .
\]
Each word has relative density $2^{-\dim C}$, also in each
compatible fixed reduced progression.
In particular $C+t$ occurs uniformly on the half of primes in
$\PP_3$ meeting $p$. For $t=0$ only $h+2+|\mathcal L|$ fixed
primes are needed, and the selection has relative density $3/4$.
\end{theorem}

\begin{proof}
Start with independent vertices $X=U\oplus W$,
$U=\langle x,p\rangle$, using the same letter for a set of
vertices and its span. For a finite set $Y$ write $B_Y$ for the
first form on the twist by the product of its signed primes.
Extend $\lambda\in\mathcal L$ by zero on $U$.
For a new prime $r\in\PP_1$ with row $\lambda$ on $X$ put
\[
   \Delta_r=(B_{X\cup\{r\}}+B_X)|_{\ker\lambda}.
\]
The single-space variant just proved lets us choose $\Delta_r$
arbitrarily alternating on $\ker\lambda$.

We justify adding these changes even in the presence of the
other primes. Let $I$ be any set of other auxiliary vertices,
possibly including $q$. On classes of $X$ annihilated by
$\lambda$ and the rows of all vertices in $I$ we have
\begin{equation}\label{insert}
        B_{X\cup I\cup\{r\}}+B_{X\cup I}=\Delta_r .
\end{equation}
Indeed the marked classes satisfy the local conditions on all
four twists by \eqref{kernel}. Use the comparison of
Section~\ref{row} with the character of $r$ in both insertions,
keeping the same cochains.
At $r$ and the primes of $I$ both inputs vanish locally and the
same coboundary lift works. At split places take the split lift.
At every remaining finite place the comparison extension is
unramified quadratic. The extra twist $\prod_{i\in I} i^*$ is
a unit there, hence a square over that extension at odd places.
At two it is $1\bmod4$, so is also a square over the unramified
quadratic extension. The induced Kummer conditions therefore agree by Shapiro
\cite[Example 4.6 and \S8.2]{MSt}. The same local lifts give
identical contributions. This proves
\eqref{insert} without conditions on edges between auxiliaries.

Choose a linear map $T$ of $W$ with no eigenvector over $\F$,
for instance multiplication by an element of $\mathbb F_{2^h}$
outside $\F$. For each $\lambda$ choose two distinct primes
with that row. Give the first zero change, and the second
the restriction of
\[
             x^\vee\wedge(\lambda\circ T),
\]
where $x^\vee$ is the $x$ coordinate and $\lambda\circ T$
is extended by zero on $U$. Take all primes distinct.
For column $w=u_j$ choose $h-1$ members of $\mathcal L$
forming a basis of its annihilator. At least one satisfies
$\lambda(Tw)=1$, since $Tw\notin\langle w\rangle$.
Take the zero-change copies throughout, except that for
$t_j=1$ use the second copy at one such member.

Use all of $X$, these $h-1$ primes and $q$. The auxiliary
columns on $X$ are independent, so the kernel before adjoining
$q$ is exactly $U\oplus\langle w\rangle$ with zero auxiliary
coordinates. Let $u=z(p)x+z(x)p$ and choose $v\in U$ with
$z(v)=1$. The surviving plane has basis $u,w+z(w)v$.
By \eqref{insert} its bit is
\[
       B_{X\cup\{q\}}\big(u,w+z(w)v\big)+z(p)t_j .
\]
Indeed $x^\vee(u)=z(p)$ and the second covector vanishes
on $U$, so the selected change contributes precisely the last
term. The first term is a common uniform linear functional
of $w$. To see this, $u$ and the corrected copies of a basis of $W$ form
a basis of $X\cap\ker z$, where the first form is uniform by
the single-space variant. This proves the word law. The row
law gives the stated densities.
\end{proof}

\paragraph{An explicit parity check.}
Take $(x,p,a,b)=(13,89,317,401)$ as $X$, with $W=\langle a,b\rangle$.
Require $q$ to meet just $p$ on $X$. For each auxiliary $r$ in
the table take the twist by $-13\cdot89\cdot317\cdot401\cdot r q$.
The entries are plane bits.
\begin{center}
\begin{tabular}{rcccc}
\toprule
$r$ & 421 & 557 & 509 & 577\\
Neighbours on $X$ & $b$ & $a$ & $a,b$ & $a$\\
\midrule
$q=79$   &0&0&0&1\\
$q=487$  &0&1&1&0\\
$q=3659$ &1&0&1&1\\
$q=7$    &1&1&0&0\\
\bottomrule
\end{tabular}
\end{center}
The two-descent test of Section~\ref{four} verifies independence
of $X$, the indicated rows and the entries. In fact only the
first data row is needed to determine the coset. By
\eqref{insert} the four bits are evaluations of a common
functional at $a,b,a+b,b$ plus fixed constants. Thus on this
whole row the word is
\[
                      (A,B,A+B,B+1)
\]
for independent fair bits $A,B$. Indeed at $79$ the first three bits sum to zero and the second and fourth sum to one. Both sums kill the common functional. The first three twists always
have an even number of first stops. Replacing $557$ by $577$
makes that number odd. Each pattern has relative density $1/4$.

\section{Simultaneous prescription at finite height}\label{keep}
A history of length $H$ on $S$ starts at $F_1=S$, chooses an
alternating form on $F_1$, then one on its radical, and so on by
\eqref{A2}. On zero the only choice is zero. Let $\mu$ be the law obtained
by choosing the forms uniformly at each step, independently on
the different spaces given the past. This is a finite probability
space with positive mass on every such tuple of histories.
\begin{theorem}\label{history}
Let $F_0\subset\mathcal P_1$ be finite and $I_i\subseteq F_0$ a
finite list of even subsets whose $S_i=\ker A[I_i]$ satisfy \eqref{A4}.
Fix $H\ge1$. There are $2H-1$ further fixed vertices in
$\mathcal P_1$, with product $P$, and a positive natural density
set $\mathcal Q\subseteq\mathcal P_3$ specified by a finite
Frobenius condition, with the following properties.

\begin{itemize}
\item The extra vertices together with $q\in\mathcal Q$ form $H$
  disjoint edges with no other edges among them or to $F_0$.
  The two-Selmer spaces of $E_{-n_i(q)}$, $n_i(q)=Pq\prod I_i$, are $S_i$.
\item Every tuple of histories through step $H$ occurs for a set
  of $q$ of positive upper density among primes, all with these
  same fixed vertices. More precisely, for any $\varepsilon>0$
  the vertices and $\mathcal Q$ can be chosen so that along a
  single unbounded sequence of cutoffs $X$ the distribution
  on $\mathcal Q\cap[1,X]$ has total variation distance less than
  $\varepsilon$ from $\mu$.
\end{itemize}
\end{theorem}
Here the independence hypothesis \eqref{A4} matters.
The code construction in Section~\ref{bridge} prescribes which
planes lift through the first step. It gives no joint law for
the subsequent pairings on those planes.

In particular take all nonedges in $F_0$. Independently assign
each nonedge $\{a,b\}$ a number $r_{ab}\in[1,H]$. With \emph{one}
choice of $q$ for the whole assignment, \eqref{A3} holds on all
$n=abPq$, with twist $E_{-n}$. The target event has model mass
$2^{-\sum r_{ab}}$. Old edges give trivial two-primary groups.

\begin{proof}[Deduction of Theorem~\ref{main}]
Choose disjoint independent sets $I_i$ of sizes $2m_i$
and put $d_i=\prod I_i$. Their exterior squares have disjoint
coordinate bases. Decompose each $S_i$ into planes, put
zero cross terms and give each plane its first nonzero form
at its assigned index. Equation~\eqref{A2} gives precisely the
desired cyclic factors, and $F_{H+1}=0$ gives rank zero.
\end{proof}

\subsection{Preserving classes over comparison fields}
The prime selection is the point at which the transposition
hypothesis matters. We must keep the old classes without creating
new ones, even after base change. Here are the fields we will need.
Let $D$ be a product of some old vertices, all in $\mathcal P_1$.
Allow a totally real multiquadratic field $K$ generated by square
roots of products of disjoint pairs of old vertices, split at 2
and 431. Include $K=\mathbb Q$. Consider
\[
  B=\operatorname{Res}_{K/\mathbb Q}(E_D)_K,\qquad
  W=B[2]=V[\operatorname{Gal}(K/\mathbb Q)],\qquad \pi:W\to V
\]
where $\pi$ sums the coordinates. The residual action and translations
of the indices act together. The pairing is the orthogonal sum over
the coordinates. The product polarization has a rational theta
divisor given by the sum of the origin divisors. The augmentation
filtration of the group algebra has trivial graded action of the
two-group, so $W$ has a filtration with factors $V$, in particular
no rational invariants. These facts persist under quadratic twisting.
Write $T_B=\operatorname{Sel}_2(B)$.
\begin{lemma}\label{edge}
For any finite collection of these $B$ one can adjoin a new
$p\in\mathcal P_1$ and then arbitrarily many alternatives
$u\in\mathcal P_1$, or at the last step $u=q\in\mathcal P_3$.
For each alternative the new vertices meet each other and have
no edges to old vertices. They split in every $K$. Every $T_B$
localizes to zero at both, and twisting $B$ by $t=pu$ in the first
case or $t=-pq$ in the last keeps exactly $T_B$ with its marking.
The alternatives may be taken from a fixed positive density
Frobenius set after $p$ is fixed.
\end{lemma}
\subsection{Selection}

For $p$ and ordinary $u$ require residue 1 modulo 8 and every old
vertex. For final $q$ take residue $-1$ at these moduli. Take
residue 13 modulo 431 throughout, a nonsquare. Thus all the
$K$ split at these primes by reciprocity. The product $t$ is
locally square at 2 and old vertices, and unramified at 431.
Fix a residue of $u$ modulo $p$ as well, say 1.

To see compatibility, take the joint field cut out by $V$, the
compositum $K_*$ of the old fields, all basis cocycles of the $T_B$
and all old $a_v$. Over $\mathbb Q(V)K_*$ its group embeds in a
sum of copies of $V$ as a module for $S_3$ acting trivially on
$K_*$. Indeed every $W$ restricts to such a sum under this action,
and conjugation on cocycle evaluations is the module action.
The real field $K_*$ is disjoint from $\mathbb Q(V)$ by the
imaginary sign field. There is no trivial quotient in this kernel,
so the maximal abelian subfield is precisely
$\mathbb Q(\sqrt{-431})K_*$. Complex conjugation has the required
image there. Its image in the joint field can therefore be combined
with the indicated cyclotomic labels. At this element every old
cocycle value lies in $(\sigma-1)W$ since complex conjugation
acts by a transposition on each copy and
$H^1(\langle\sigma\rangle,W)=0$ for this involution.
The old unramified classes then vanish locally. This supplies $p$.

For $u$ impose the same vanishing and require a nonzero localization
of $a_p$. Inertia at $p$ acts trivially on the old joint field
but has a nonzero value on $a_p$. Its commutator with a lift of a
residual three-cycle still has nonzero value there, since the
three-cycle minus one is invertible. This commutator fixes the
old field and all abelian labels. Its conjugates span $V$ on
$a_p$, so the localization can be prescribed in the quotient by
$\sigma-1$. Chebotarev now gives the assertion, taking the set
defined by the congruences, splitting and localization conditions
alone. In particular no pairing value is fixed in defining this set.

\subsection{Why no new classes enter}
By \cite[Theorem 4.5 and Example 4.6]{MSt},
Shapiro respects the Kummer conditions. Work over $K$ on $E_D$.
Away from $p,u$ the local conditions agree after twisting. At
old vertices and at 2 use local squareness. At 431 use splitting
and the unchanged Kummer line for an unramified twist with
multiplicative reduction of discriminant valuation one, as in
Section~\ref{base}. At real places $H^1(\mathbb R,V)=0$.
Every remaining finite place away from $p,u$ has good unramified
conditions. At $p,u$ all the old classes are locally zero.
Consequently $T_B$ embeds in the new space.

Project the new space to the ramification coordinates over $p,u$.
Its kernel is $T_B$ by transversality. Its image is stable under
$G=\operatorname{Gal}(K/\mathbb Q)$, since both curves descend.
A nonzero image contains a nonzero invariant vector, by the
fixed vector property of a two-group in characteristic two.
The two primes split completely, so such a vector has constant
entries $\lambda$ above $p$ and $\mu$ above $u$. Subtract
the restrictions of $\lambda a_p+\mu a_u$ from a preimage.
Away from $p,u$ these restrictions obey the old conditions.
At every old vertex they vanish by the prescribed nonedges and
reciprocity. This includes all possible ramification of $K$ or $D$.
At the other places use the base Kummer conditions and restriction.

The difference now has unramified localizations above $p,u$, hence
belongs to $T_B$ and is zero locally there. But the subtracted
combination has coordinates $(\mu,\lambda)$ over $p$ and
$(\lambda,\mu)$ over $u$, since the new pair is an edge. Membership
in both new ramified lines forces $\lambda=\mu=0$, a contradiction.
This proves Lemma~\ref{edge} over every field on the list.
\subsection{A finite array of choices}

Fix an integer $L\ge2$ for the number of alternatives. Start with
$E_{\prod I_i}$ for all $i$. At step $k<H$ apply Lemma~\ref{edge} to the
entire current list, treating every vertex chosen so far as old.
Take a common $p_k$ and $L$ distinct alternatives $u$ with
$t_k(u)=p_k u$. For the next step retain the old list and include,
for every current $B$, all its twists $B^{t_k(u)}$ and every
\begin{equation}
 \operatorname{Res}_{\mathbb Q(\sqrt{uv})/\mathbb Q}
                    (B^{t_k(u)})_{\mathbb Q(\sqrt{uv})}
                          \quad(u\ne v\text{ in this step}). \label{A8}
\end{equation}
The ratio of the two twist parameters has square class $uv$.
Each path through these operations uses at most one pair per
step. The pair fields on that path are independent by ramification.
They are real and split at 2 and 431 by the congruences. Transitivity
of restriction and disjointness put every entry in the form required
by Lemma~\ref{edge}. The list is finite however large $L$ is. The adjacencies
between alternatives of the same step are immaterial. At step $H$
take $p_H$ and the whole final set $\mathcal Q$ of Lemma~\ref{edge} with
$t_H(q)=-p_H q$. For each earlier choice the marked two-Selmer
space is unchanged under every subsequent sequence of twists.
A new restriction \eqref{A8} can have a larger space. It is included
before making any later choices precisely for that reason.

The dimensions on a single path have a bound independent of $L$.
Its module has at most $2^{H-1}$ factors $V$ and its bad places,
including 2 and infinity, lie in a set $\Sigma$ of size bounded
in terms of $F_0,H$ alone. The primes of unused alternatives
need not be in $\Sigma$. For $V$ the global $H^1$ unramified
outside $\Sigma$ injects into the sum over $\Sigma$ of local
$H^1$ modulo base Kummer conditions by base vanishing.
Local dimensions are bounded by the local Euler characteristic
formula and duality, with 2 and infinity fixed. The same bound
times the number of factors works for $W$ by the long exact
sequences on the Galois group unramified outside $\Sigma$.
This bounds every $T_B$ on a path, since Selmer classes are
unramified at the remaining places.
\section{Descent on the pairing index}
We now use the isogeny and commutator of
\cite[Vol.~IV, proof of Theorem H]{Book}. The estimates must
respect the simultaneous conditions at unused alternatives,
and only the final prime tends to infinity.
\subsection{A comparison identity}

Take two choices $u,v$ at the same earlier step and write $B_u,B_v$
for the twists of $B$ there. Suppress any common subsequent twist.
Let $A'$ be \eqref{A8} with that common twist too. The map
\[
 \phi:B_u\times B_v\longrightarrow A',\qquad
                   (P,Q)\longmapsto(P+Q,P-Q)
\]
in geometric coordinates descends because the other coset switches
the two target factors and negates the relative identification of
the source factors. For product polarizations $\phi^\dagger\phi=[2]$.
On two-torsion $\phi$ kills the diagonal and
$\phi^\dagger=(\rho,\rho)$ with $\rho$ the sum of the two blocks.
Write $\rho$ also for the induced cohomology map.

For $j\ge2$ take $x,y$ in both $j$-th spaces and put
$T=F_{A',j-1}$, $C=C_{A',j-1}$, $K_0=\ker(\rho|_T)$.
There are lifts $X,Y\in T$ of $x,y$ orthogonal to $K_0$, and
for any such choices
\begin{equation}
 C_{u,j}(x,y)+C_{v,j}(x,y)=C(X,Y). \label{A9}
\end{equation}
Indeed lift $(x,x)$ to a pair $w$ in the $2^j$-Selmer groups.
Then $2^{j-1}\phi w=0$, so $X=2^{j-2}\phi w$ is in $T$.
Applying $\phi^\dagger$ gives $(x,x)$, and
$C(X,k)=\langle w,\phi^\dagger k\rangle_{\rm CT}=0$ for $k\in K_0$.
For the analogous lift $w'$ of $(y,y)$,
$C(X,Y)=2^{j-2}\langle\phi w,\phi w'\rangle_{\rm CT}
=2^{j-1}\langle w,w'\rangle_{\rm CT}$ by
\cite[Theorem 1.3(ii) and Example 1.4]{MS}.
Two allowed lifts differ in $K_0\cap K_0^\perp$, proving
independence. Adding $\rho^*\beta$ to $C$ preserves the lift
tests and adds exactly $\beta(x,y)$ to the right of \eqref{A9}.

\subsection{The cancellation needed}

At an intermediate stage take $d$ disjoint pairs of alternatives
from distinct earlier steps, one pair from each step already
compared. For $J\subseteq[d]$ write $K_J$ for the compositum of
their pair fields with indices in $J$ and $\pi_J$ for the sum on
$W_J=V[\operatorname{Gal}(K_J/\mathbb Q)]$. Take a list of entries
from the array at this stage, each over some $K_{J_i}$, and apply
the remaining $j-1$ ordinary choices and the final twist to each.
We allow any fixed bound on the length of the list, independent
of $L$. Keep the same markings throughout.
\begin{lemma}[Weighted cancellation]\label{cancel}
Fix earlier forms through step $j-1$ on this list. This fixes
the $F_{i,j}$. For $t_i\in\bigwedge^2 F_{i,j}$ put
\[
 t_*=\sum_{J_i=[d]}(\bigwedge^2\pi_{J_i})t_i
                   \quad\text{in }\bigwedge^2 H^1(\mathbb Q,V).
\]
Use the function $f=(-1)^{\sum_i C_{i,j}(t_i)}$ on that event
and zero elsewhere. If $t_*\ne0$, then
\begin{equation}
 \limsup_{X\to\infty}\ \sup_{|w|\le1}
 \left|\mathbb E_{\mathbf u}\mathbb E_{q\in\mathcal Q,\ q\le X}
                       w(\mathbf u) f(\mathbf u,q)\right|
                       \le \delta_j(L),\qquad \delta_j(L)\to0. \label{A10}
\end{equation}
Here $\mathbf u$ ranges uniformly over the $j-1$ remaining
ordinary choices. The complex weight $w$ may depend on $X$ and these choices,
but is independent of $q$. The bound depends only on $F_0,H$ and
the length bound, in addition to $j,L$. No uniformity in the
prime cutoff before taking the limit is required.
\end{lemma}
\begin{proof}
For $j=1$ all classes of the list are locally zero at $q,q_0$
by Lemma~\ref{edge}. Apply \eqref{A6} to every entry, including $p_H$ among
the old places. The relative character splits there by the fixed
congruence. Take $h,h'$ fixing $V$ and every old pair field,
with prescribed evaluations on the span of the projected classes
as in Section~\ref{joint}. At a member of pair $k$ choose inertia $g_k$
acting on that pair and trivially on the other $d-1$ pairs.
It fixes $V$. Put $b_0=h$ and $b_k=[g_k,b_{k-1}]$. Each $b_k$
fixes all the modules, including those outside the selected list,
since $b_0$ fixes them and their action kernels are normal. For
each selected cocycle $x$,
\[
                     x(b_k)=(g_k-1)x(b_{k-1}).
\]
Thus $x(b_d)=0$ if an index is missing. For the full set the
product of the differences is the group norm in characteristic
two, giving the constant vector with entry $(\pi_J x)(h)$.

The commutator $[b_d,h']$ now kills \emph{every} cocycle used to
select $\mathcal Q$, including those on other paths and $a_{p_H}$,
because both elements act trivially on each such module. It also
fixes the congruences. Its effect on \eqref{A5} for a full set is
\[
 e((\pi_J x)(h),(\pi_J y)(h'))+
 e((\pi_J x)(h'),(\pi_J y)(h)).
\]
Indeed pairing a constant vector with a vector of entries uses
the sum of those entries. On the other sets it gives zero.
As in Section~\ref{row} these operations yield every translation
\begin{equation}
     C_i\longmapsto C_i+\pi_{J_i}^*\beta
            \quad(J_i=[d]),\qquad C_i\longmapsto C_i
            \quad(J_i\ne[d]), \label{A11}
\end{equation}
where $\beta$ is alternating on the span of the projected
classes. Choose $\beta(t_*)=1$. Chebotarev gives cancellation
on $\mathcal Q$ by this sign change, proving \eqref{A10} with
$\delta_1=0$. All choices of sections are harmless on the
subgroup fixing the modules.

For $j\ge2$ write $\mathbf u=(u,\mathbf v)$. Apply Cauchy--Schwarz
to the average over $(\mathbf v,q)$, leaving $u$ inside the
square. The square of the quantity inside \eqref{A10} is bounded by
\begin{equation}
 \frac1L+\frac1{L^2}\sum_{u\ne v}
 \left|\mathbb E_{\mathbf v,q}
 w(u,\mathbf v)\overline{w(v,\mathbf v)}
                 f(u,\mathbf v,q)f(v,\mathbf v,q)\right|. \label{A12}
\end{equation}
For a distinct pair add its field as index $d+1$. For each old
entry put its two twists and \eqref{A8} in a new list. The twists omit
the new index and the restriction adds it, with projection
$\pi_{J_i}\rho$.

Partition the product of the two $f$'s by all histories on the
new list through step $j-2$. In each part it is a bounded function
of the step $j-1$ forms. Indeed the two old indicators are now
tests on the twists, and on their common event \eqref{A9} computes the
sign, expanding each $t_i$ into simple wedges. On formal tuples
of forms put this function equal to zero if either indicator
fails or a required orthogonal lift fails to exist. These rules
agree with the original product on actual tuples.

Use \eqref{A11} on the new full sets. It fixes both indicators, and it
preserves the lift tests since the added forms factor through
$\rho$. On successful lifts it multiplies the sign by
$(-1)^{\beta(t_*)}$. If the tests can succeed, the projected
span contains all projected inputs needed for $t_*$ by the lift
equations. Choose $\beta(t_*)=1$ there. If the tests always
fail the function is zero. Thus Fourier expansion on the finite
space of step $j-1$ forms involves only characters nontrivial on
the new translations, since the function changes sign under one
of them. Each character has nonzero new projected sum and \eqref{A10}
applies one step lower with the new earlier history and weight
$w(u,\mathbf v)\overline{w(v,\mathbf v)}$.

The number of parts and characters is bounded independently of
$L$ by Section~\ref{keep}, with list length at most tripled in each reduction.
Fourier coefficients have modulus at most one. For each fixed $L$
there are finitely many pairs in \eqref{A12}, so we may first take the
limsup in $X$. This gives
$\delta_j(L)^2\le L^{-1}+C\delta_{j-1}(L)$ as an available bound,
using the enlarged length bound on the right. It tends to zero.
\end{proof}
\subsection{Fixing every choice except the last prime}

For step $j\le H$ fix the first $H-j$ choices arbitrarily, use the
last $j$ steps and take $d=0$. The initial spaces are unchanged.
By \eqref{A4} each nontrivial character at step $j$ has $t_*\ne0$,
since the exterior squares of the surviving subspaces inject into
those of the original spaces. Average \eqref{A10} over the fixed choices.
There are finitely many for fixed $L$, and weights on the entire
ordinary array are still allowed.

For clarity let $\nu_{\mathbf u,X}$ denote the empirical history
law for one complete ordinary choice $\mathbf u$ with $q$ uniform
in $\mathcal Q$ up to $X$. For each earlier event $A$ specifying
the entire past and each next tuple $c$ among $N_A$ formal
possibilities, Fourier inversion expresses
$\mathbf{1}_{A,c}-\mathbf{1}_A/N_A$ as an average of the nontrivial
characters times $\mathbf{1}_A$ with coefficients of modulus at
most one before division by $N_A$. Take the weight to be the
sign of the conditional average of this difference for each
$\mathbf u,X$, with sign zero at zero. Thus \eqref{A10} bounds the
mean absolute difference. Starting with mass one and iterating
this estimate over the finite history tree gives
\begin{equation}
 \lim_{L\to\infty}\limsup_{X\to\infty}
     \mathbb E_{\mathbf u}
     \|\nu_{\mathbf u,X}-\mu\|_{\rm TV}=0 . \label{A13}
\end{equation}
This use of weights is what allows one fixed set of primes to
work for all assignments.

Choose the tolerance smaller also than half the smallest model
atom. Take $L$ large enough in \eqref{A13}. At every sufficiently
large cutoff there is an ordinary choice within that tolerance.
There are only $L^{H-1}$ choices, so one recurs along an unbounded
sequence. Its fixed vertices, together with $p_H$, give $P$.
Every atom has positive relative frequency along those same
cutoffs, and $\mathcal Q$ has positive natural density among
primes. This proves Theorem~\ref{history}. The argument gives neither a
bound for the first successful prime nor convergence of all the
higher frequencies along all cutoffs.
\section{Four prime factors and an exceptional set}\label{four}
We now hold the number of prime factors at four, so only one
auxiliary edge is available. Write $B_D$ for $C_1$ on $E_D$ and
$B_D^{(2)}$ for $C_2$ on its radical.
Take \emph{any} two distinct nonadjacent $a,b\in\mathcal P_1$.
Let $p\in\mathcal P_1$ be different from both and adjacent to
neither. Keep $p$ fixed and take
\[
  \mathcal R_p=\{q\in\mathcal P_3:A_{aq}=A_{bq}=0,\ A_{pq}=1\}.
\]
The two-Selmer space at $D=-abpq$ is
$S=\langle x,y\rangle$, $x=a_a,\ y=a_b$.
Let $r_p(q)$ be the first nonzero index, with the convention
of Section~\ref{base}. Thus $r_p(q)=r<\infty$ is equivalent to
$\Sha_{-abpq}\simeq(\Z/2^r\Z)^2$. By Theorem~\ref{first},
$r_p(q)=1$ has relative natural density $1/2$ in $\mathcal R_p$.
Partition the third primes by
\[
             \tau_p=B_{abp}(x,y)\in\mathbb F_2.
\]
Both types have positive natural density by the variant at the
end of Section~\ref{row}, applied to the plane $S$ with zero row
on $a,b$ and moving prime in $\PP_1$.
For primes in $\mathcal R_p$ write $P_p(X)$ for the proportion
through $X$ with $r_p(q)=2$, and $T_p(X)$ for the proportion with
$r_p(q)>2$, including infinity. All prime limits below use a common
upper bound on $q$ and each finite list of third primes stays fixed.
\begin{theorem}\label{exception}
For any two distinct $p,t$ of the same type, and for either choice
$U_p=P_p$ or $T_p$ and independently $U_t=P_t$ or $T_t$,
\begin{equation}
 \liminf_{X\to\infty}(U_p(X)+U_t(X))\ge 1/32. \label{B1}
\end{equation}
Thus in each type at most one third prime fails to have both
events of relative upper density at least $1/64$. For any finite
list $J$ of one type,
\begin{equation}
 \limsup_{X\to\infty}\ \sum_{p\in J}
                  \big(P_p(X)-1/4\big)^2\ \le\ 1/2 . \label{B2}
\end{equation}
In particular along \emph{any prescribed common sequence of cutoffs
on which the individual frequencies converge}, the limiting
deviations within each type are square summable, with total square
sum at most $1/2$. This gives no individual limit by itself.
\end{theorem}
\subsection{First forms on overlapping rows}
Work throughout on $q$ missing $a,b$. Define
\[
        \theta(q)=B_{-abq}(x,y)+B_{ab}(x,y).
\]
For every $p$ as above,
\begin{equation}
 B_{-abpq}(x,y)=\tau_p+\theta(q). \label{B3}
\end{equation}
To see this, compare insertion of $p$ before and after twisting
by $-q$. Use the sum and intersection comparison
\cite[\S8.2]{MSt} and the cochains of Section~\ref{row}.
The two comparisons use the same character of $p$ and the same
inputs. At $p,q$ the inputs are locally zero and the same
coboundary lifts work. At every other place where the character
splits use the split lift. At the remaining places it is unramified
quadratic, and $-q$ is a local unit at the finite ones. At odd
places any such unit becomes square over the unramified quadratic
extension. At two, $-q\equiv1\bmod4$ is already square or defines
the unramified quadratic extension. Thus the induced Kummer
conditions agree by Shapiro. This proves equality of changes
without a residue restriction on $p$ or $q$ beyond the stated ones.

For one fixed type $\tau$ let $\mathcal Q$ be the primes missing
$a,b$ in $\mathcal P_3$ with $\theta(q)=\tau$. On the primes
missing $a,b$ this last bit is fair even after fixing the row at
all other listed vertices by the variant in Section~\ref{row}.
Hence in $\mathcal Q$ the indicators $I_p=A_{pq}$ for $p\in J$
are independent fair bits in natural density. For $I_p=1$ the
plane $S$ survives to the second form by \eqref{B3}. Write
\[
         b_p=B_{-abpq}^{(2)}(x,y),\qquad f_p=(-1)^{b_p}.
\]
The signs are only used where $I_p=1$ in $\mathcal Q$. For this
conditional law $b_p=1$ is the desired stopping event.
\subsection{Comparing two third primes}
For distinct $p,t$ of this type set $K=\mathbb Q(\sqrt{pt})$ and
\[
  R=\operatorname{Res}_{K/\mathbb Q}(E_{abp})_K,\qquad
  W=R[2],\qquad 0\longrightarrow V\xrightarrow{\Delta}W
                         \xrightarrow{\pi}V\longrightarrow0 .
\]
The maps are diagonal and sum. The two geometric coordinates have
the orthogonal sum Weil pairing. The modules and maps persist under
the twist by $-q$. In particular diagonal is adjoint to sum.
Write $T=\operatorname{Sel}_2(R)$ and $T_q=\operatorname{Sel}_2(R^{(-q)})$.
The product polarization has a rational theta divisor and $W$
has no rational invariants, as in the
construction of Section~\ref{keep}.
\begin{lemma}\label{test}
On $q\in\mathcal Q$ with $I_p=I_t=1$ there are lifts
$X,Y\in T\cap T_q$ of $x,y$ through $\pi$, locally zero at $q$.
They can be chosen from a fixed finite list by Frobenius conditions.
Put $r=\Delta(a_p+a_t)$, $s=\Delta a_q$ and let $C$ be the
first pairing on $T_q$. Then
\begin{equation}
 D_{pt}=(C(X,r),C(Y,r)),\qquad H_{pt}=C(X,Y) \label{B4}
\end{equation}
are determined by finite Frobenius tests in $q$, and
\begin{equation}
 D_{pt}=0\quad\Longrightarrow\quad b_p+b_t=H_{pt}. \label{B5}
\end{equation}
\end{lemma}
\begin{proof}
The old two-Selmer spaces on $E_{abp},E_{abt}$ are
$S+\langle a_p\rangle,S+\langle a_t\rangle$. Their intersection
is $S$ and the sum of first forms vanishes there by the type
condition. By \cite[\S8.2, (8.2)--(8.4) and Theorem 8.4]{MSt}
this radical is exactly $\pi T$. Choose old lifts $X_0,Y_0$ there.
The diagonal of any class satisfying the local sum conditions
belongs to $T$ by the same sequence, so $\Delta a_p,\Delta a_t$
belong to $T$.

At $q$ the old lifts are unramified and their projections vanish
locally. On unramified cohomology the sequence is right exact
by taking Frobenius coinvariants. Therefore each localization
is zero or the image of the nonzero unramified class on $V$,
represented by $a_p$ since $I_p=1$. Add $\Delta a_p$ when
necessary to kill it. The test uses only the action and the old
cocycles on Frobenius, also when $q$ is inert in $K$.

Away from $q$ the old local Kummer conditions on $R$ persist.
Work over $K$ by \cite[Example 4.6]{MSt}.
At $p,t$ the elliptic curve over $K$ has good reduction since
the valuations of the old twisting parameter are even there.
At $a,b$ either $K$ splits and the unique ramified twist line
applies, or the new unit becomes square. At two $K$ is unramified
or split and $-q$ is an unramified twist of a good curve, so use
\cite[Lemma 2.10(v)]{MR}. At 431 the field splits
and $-q$ is a square. At infinity $H^1(\mathbb R,V)=0$.
Elsewhere use good unramified conditions. This proves the lift
assertion. Also $r$ is locally zero at $q$, as the two
unramified localizations cancel.

For the twists after $-q$, the kernel $K_0$ of $\pi$ on $T_q$ is
\begin{equation}
 K_0=\Delta S+\langle r,s\rangle. \label{B6}
\end{equation}
Indeed the local sum conditions relax $p,t$ and impose the
ramified lines at $a,b,q$. The marked basis on these five
vertices spans the relaxed space by base vanishing. The sole
remaining equation is equality of the $p,t$ coordinates from
the row at $q$. The sum and intersection sequence identifies
the kernel with the diagonal of this space, injectively since
$V$ has no invariants. By adjunction $\Delta S$ pairs trivially
with $T_q$, since the first form on $E_{-abpq}$ vanishes and
$\pi T_q\subseteq S$.
Apply the sum and difference isogeny \eqref{A9}
at step two to the two twists. It gives lifts $X',Y'$ orthogonal
to $K_0$ with $C(X',Y')=b_p+b_t$. The isogeny applies to this
pair since their ratio has square class $pt$ and both planes
survive. If $D_{pt}=0$, the differences $X-X',Y-Y'$ belong to
$K_0\cap r^\perp$. This space is totally isotropic. Indeed modulo
$\Delta S$ it lies on the $r$ line if $C(r,s)=1$, and the entire
kernel is isotropic if $C(r,s)=0$. This proves \eqref{B5} without having
to evaluate any pairing against the moving class $s$.

Finally partition by the old Frobenius tests for $X,Y$, all rows
and residues fixing $8,431$ and the old primes. For each nonempty
part, compare to one $q_0$ in that part. The three inputs $X,Y,r$
are fixed old classes locally zero at both new primes. Apply
the local comparison \eqref{A5}--\eqref{A6}
on $W$ with character $q q_0$. This proves the Frobenius assertion
for \eqref{B4}. The test does not determine $b_p$ by itself.
\end{proof}
\subsection{A graph of comparisons}
For each $q\in\mathcal Q$ make a graph on the $p\in J$ with
$I_p=1$. Put in the edge $pt$ when $D_{pt}=0$. This graph uses
the tests in \eqref{B4}, separately for each pair with any fixed ordering.
On an edge the sign product $f_p f_t$ is known by \eqref{B5}.
\begin{lemma}[Translations]\label{translations}
Condition on the $I_p$ in $\mathcal Q$.

\begin{enumerate}
\item For a fixed present vertex $p$, the $D_{pt}$ for the other
   present vertices are independent uniform binary pairs.
\item On further fixing the comparison graph, the product $f_p f_t$
   of any two distinct vertices in the same component is a fair
   sign in natural prime density.
\end{enumerate}
\end{lemma}
\begin{proof}
Work first on the common finite refinement fixing the ordinary
rows, congruences, module actions and old cocycle tests for choosing
the lifts. Include the label $\theta$ as well. We use a single
finite normal quotient carrying these tests and the primitives
for \eqref{B4}. Tests of localization and the choices by zero versus
nonzero localization are conjugacy invariant. As in
Section~\ref{row},
choose $h,h'$ trivial on $V$ and all the pair fields with arbitrary
prescribed evaluations on the independent classes
$x,y,(a_p)_{p\in J}$. The pair fields are abelian, so fixing them
does not reduce the image.

Multiplication of Frobenius by $[h,h']$ fixes all the old cocycles
used in choosing lifts, since $h,h'$ act trivially on every $W$.
For $Z=X$ or $Y$, the change in $C(Z,r)$ is
\[
 e((\pi Z)(h),(a_p+a_t)(h'))+
 e((\pi Z)(h'),(a_p+a_t)(h)).
\]
This follows from the coboundary equation for the primitive,
since pairing with a diagonal vector takes the sum of the other
coordinates. Take $h$ evaluating only on $x$ or only on $y$,
and $h'$ only on $a_t$, with values pairing to one. This fixes
$\theta$, whose change uses $x,y$ alone. It flips the chosen
entry on every pair incident with $t$. In a star around $p$
it flips exactly one chosen entry. This proves part 1 by
Chebotarev. We do not assume independence around cycles.

Next take $h,h'$ evaluating only on $x,y$ respectively with
values pairing to one. For a vertex $p$ take inertia $g$ at $p$.
It fixes $V$ and swaps the two coordinates exactly on those
comparison modules whose pair contains $p$. Set $k=[g,h]$.
For any old cocycle $Z$ on any such module,
\[
                 Z(k)=(g-1)Z(h).
\]
Thus $Z(k)$ is the constant vector with entry $(\pi Z)(h)$
on incident pairs and zero elsewhere. The element $[k,h']$
again fixes the old evaluations, the abelian tests and $\theta$.
It adds zero to both entries of every $D$ because $\pi r=0$.
It adds one to $H$ exactly on pairs incident with $p$, by the
same commutator formula applied to $X,Y$. This is a bijection
on the finite quotient fixing the comparison graph. On a
fixed simple path from $p$ to another vertex, the product of
the signs $(-1)^H$ along the path therefore changes sign.
By \eqref{B5} that product equals the desired endpoint product.
Chebotarev proves part 2.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{exception}]
For $p,t$ of the same type, condition initially only on $q$ missing
$a,b$ in $\mathcal P_3$. The type condition on $\theta$ has
probability $1/2$, the two adjacencies both hold with conditional
probability $1/4$, the comparison edge occurs with conditional
probability $1/4$, and each product sign occurs on it with
conditional probability $1/2$. Thus each sign on this event
accounts for $1/64$ of the initial primes. For either chosen
outcome at each vertex, one product sign rules out failure at
both vertices. Each individual row has relative size $1/2$ in
the initial primes. Dividing by this proportion gives \eqref{B1}.
If two distinct vertices each had an outcome with upper density
less than $1/64$, choosing those outcomes would contradict \eqref{B1}.

For \eqref{B2} let $N=|J|>0$, and now average over $\mathcal Q$ through
$X$. Write $M(q)$ for the number of components on present vertices.
Given $I_p=1$, the degree of $p$ has limiting binomial law
with parameters $N-1,1/8$ by part 1 of Lemma~\ref{translations} and the independent adjacencies.
Counting a component by the sum of reciprocal closed degrees gives
\[
 \limsup_X\mathbb E M \le
 \lim_X\mathbb E\sum_{I_p=1}\frac{1}{1+\deg p}
 =\frac{N}{2}\int_0^1(7/8+t/8)^{N-1}\,dt
 =4(1-(7/8)^N).
\]
For real weights $u_p$, set $Z_L=\sum_{p\in L}u_p f_p$ on each
component $L$. By part 2 of that lemma all off-diagonal terms cancel in the limit,
so
\[
           \lim_X\mathbb E\sum_L Z_L^2=\tfrac12\sum_{p\in J}u_p^2 .
\]
This calculation uses only products of two signs within a component.
The signs themselves need have no limiting means. Applying Cauchy
first over components and then over primes gives
\[
 \limsup_X\left|\sum_p u_p\mathbb E(I_p f_p)\right|^2
       \le 2\sum_p u_p^2 ,
\]
where $I_p f_p$ is taken as zero at absent vertices. Passing to
a convergent subsequence of the finite vector of means proves
the same bound 2 for the limsup of its squared norm. Finally
\[
 \mathbb E_{\mathcal Q,\ q\le X}(I_p f_p)
                    =\tfrac12-2P_p(X)+o(1).
\]
Indeed $\mathcal Q$ and $\mathcal R_p$ have equal prime density,
their intersection has half that density, and every stop at two
is in the intersection. This gives \eqref{B2}.
\end{proof}
The loss of the individual sign is explicit. In a component,
multiplying all signs by $-1$ preserves every edge observation.
The graph estimates do not prohibit choosing the remaining sign
so that a particular specified vertex always has $b_p=0$ when
present. Thus the comparisons alone do not prove infinitude at
$181$. No inference from square summability to a limit for this
named member is valid.
\subsection{Three concrete choices}
For $a=13,b=137$ the third primes $73,181,193$ are all admissible
and $q=367$ belongs to all three rows. One can check this directly
by two-descent. For each $p$ in that order the two-Selmer dimensions
at
\[
  ab,\ ap,\ bp,\ -367a,\ -367b,\ -367p,\ -367abp
\]
are $(2,2,2,2,2,0,2)$, and the first pairing at the last parameter has rank two.
The supplement verifies these small inputs with the two-descent
and Cassels pairing in \cite[entry \texttt{ellrank}]{PARI}.
For output $[r,R,s,L]$ the upper rank bound $R$ plus the pairing rank $s$
is the two-Selmer dimension since $V$ has no rational invariants.
The graph follows by \eqref{kernel}, and \eqref{B3} makes all
three types equal. Thus at least two of these three fixed families
have infinitely many stops at two.

\section{An individual sign as a product of residue symbols}\label{sign}
Keep any admissible $a,b,p$. Put $A_q=E_{-abpq}$, and call
$q\in\mathcal R_p$ a survivor if $r_p(q)>1$. On these primes set
\[
 b(q)=B_{-abpq}^{(2)}(x,y)=\mathbf{1}_{\{r_p(q)=2\}}.
\]
We now compare $q$ to a fixed survivor $w$. The class $a_p$
repairs the local four-Selmer lift at $q$. Its two contributions
cancel. The remaining product of quadratic symbols of conjugate
values at primes over the same rational prime is a spin.
\begin{theorem}\label{symbol}
There are at most two fields $J$ of degree 96 in the construction
below. In them a finite union of narrow ray classes of degree-one
primes counts each $q$ with $r_p(q)>1$ exactly twice, and no other
rational primes, away from the fixed bad places. Take two primes
$\mathfrak q,\mathfrak w$ in the same one of these classes, over
distinct $q,w$. Write $(z)=\mathfrak q/\mathfrak w$ with $z$ positive
at every real place and congruent to one at the finite modulus.
Then
\begin{equation}
 (-1)^{b(q)+b(w)}
     =\left(\frac{P(z)}{\mathfrak q}\right)_J
      \left(\frac{P^t(z)}{\mathfrak w}\right)_J. \label{C1}
\end{equation}
Here $P$ multiplies 48 specified conjugates and $P^t$ uses the
reverse relation. Neither product includes the identity embedding.
The first symbol reduces to three symbols in a degree-eight field,
at two linear primes and one quadratic prime above $q$. The second
symbol has fixed denominator once $w$ is chosen. Formula \eqref{C1} is
unconditional and needs one initial bit per class. We denote the quadratic residue
symbol at an odd prime $\mathfrak v$ of $J$ by $(\,\cdot\,/\mathfrak v)_J$.
\end{theorem}
\subsection{Fields and markings}
We use inhomogeneous cochains and denote cup products here by $\smile$. Products of vector cochains include
the Weil pairing in the indicated order. Fix cocycles $x=a_a$,
$y=a_b$ and $u=a_p$. On the survivors $x,y$ lift to four-Selmer.
Set $\Sigma=\{2,431,a,b,p,\infty\}$.

Choose a primitive $d\gamma=y\smile x$ in $\mathbb F_2$ unramified
outside $\Sigma$. This is possible by Kummer isotropy on $E_{abp}$,
Brauer injectivity and subtraction of quadratic characters to kill
extra odd inertia. At a marked place over a prime of our row we may
take Frobenius to act by a fixed transposition $\sigma$ on $V$ and
to have $x=y=0$ on it. Indeed the two local classes vanish, and
conjugation can simultaneously change their two coboundary vectors
arbitrarily by Section~\ref{joint}.
The value of $\gamma$ there is independent of such a marking by
local comparison \eqref{A5}--\eqref{A6}.
Use two disjoint parts according to that value. On the part of
value one add the quadratic character of $-1$ to $\gamma$, as
$q\equiv3\bmod4$. Thus in each part the chosen primitive has value
zero. We use its own field for each part.

The following action on $\mathbb F_2\oplus V\oplus\mathbb F_2$
has image $G$ of order $6\cdot4^2\cdot2=192$,
\begin{equation}
 g(d,v,c)=(d,g v+d x(g),c+e(y(g),g v)+d\gamma(g)). \label{C3}
\end{equation}
The primitive equation gives the action. All pairs of translations
occur over the residual field, and their commutators give the
independent central flip, proving the order. Let $N$ be its field.
Use $s=(\sigma,0,0,0)$ in the coordinates
$(g|_V,x(g),y(g),\gamma(g))$, $H=\langle s\rangle$, $J=N^H$.
On $G/H$ take the invariant relation with row at $H$ given by
$\gamma(h)=1$ on $hH$. This is well defined since multiplication
on either side by $s$ preserves $\gamma$. Define
\begin{equation}
 P(z)=\prod_{\gamma(h)=1}h(z),\qquad
 P^t(z)=\prod_{\gamma(h^{-1})=1}h(z) \label{C4}
\end{equation}
with each product over cosets $hH$. The results belong to $J$.

For a prime in this part the degree-one primes of $J$ correspond
to markings with Frobenius $s$, modulo $H$. There are eight.
Indeed $C_G(s)$ has residual action in $\langle\sigma\rangle$,
translations in the two fixed lines and arbitrary central bit.
Divide its order 16 by two. Equivalently fix one marked place of
$N$ and use the cosets fixed by $s$.

For each survivor $w$, choose four-Selmer cocycles $x_4,y_4$ of
$A_w$ with doubles the \emph{given} cocycles $x,y$. Call a marking
normalized if both lifts vanish on its inertia. This condition
depends only on the marked degree-one prime in $J$.

\begin{itemize}
\item Both lifts are local coboundaries at $w$. A Kummer point reducing
  to zero modulo two is twice a local point. The group of local
  points modulo two is generated by the nonzero rational two-torsion
  point. Indeed its size is two by the odd residue characteristic
  and the transposition, and that point has no rational half since
  inertia acts by $-1$ on four-torsion. Doubling a local point
  therefore gives zero modulo four.
\item For a local coboundary $dD$ of the lift, $2D\in V^\sigma$,
  since the prescribed residual cocycle vanishes locally. The lift
  vanishes on inertia exactly when $2D=0$. Then subtracting a
  coboundary of an element of $V$ makes it identically zero locally.
  Choices of global lifts differ by a $V$-cocycle in the Selmer
  plane, by Kummer compatibility with inclusion. These differences
  are unramified at $w$.
\item Under conjugation by $h$, the vector $2D$ goes to
  $h(2D)+x(h)$ for the first lift, and likewise with $y$ for
  the second. This follows by conjugating the coboundary. Elements
  above $H$ preserve the zero test, and the centralizer supplies
  all four pairs of fixed-line translations with equal multiplicity.
  Thus precisely two of the eight markings are normalized.
\end{itemize}
\subsection{Transport within a ray class}\label{ray}
In $J$ take the modulus consisting of all real places, $8$ at
the dyadic places and exponent one above the odd primes of $\Sigma$.
Keep exactly the ray classes containing a normalized degree-one
prime $\mathfrak w$ of a survivor in this part. We show that
\emph{every} degree-one prime $\mathfrak q$ in any kept class is
likewise normalized and lies over a survivor in the same part.

On $G_J$ the following functions are quadratic characters.
\begin{itemize}
\item The action on $N/J$ is a character. For the unique nonzero
  functional $\lambda$ on $V/(\sigma-1)V$, so is $\lambda u$,
  since the action preserves $\lambda$.
\item Choose $\eta$ with $d\eta=y\smile u$ unramified outside $\Sigma$
  as for $\gamma$, using the common Selmer group on $E_{abp}$.
  Then $\eta|_{G_J}$ is a character since $y|_{G_J}=0$.
\end{itemize}
All are unramified outside $\Sigma$ and trivial on the local ray
units, which are squares there. By ray reciprocity \cite[V, Theorem 3.5]{Milne}
their values agree at $\mathfrak q,\mathfrak w$. In particular
Frobenius is $s$, and $\lambda u=1$. The norm of the generator $z$
in Theorem~\ref{symbol} is $q/w$, positive and locally square on $\Sigma$.
This also fixes $q\bmod 8$ and $(q/431)$. The local comparison
\eqref{A5}--\eqref{A6} applied to $y,x$ gives equality of the two first pairings,
since $x=y=\gamma=0$ on both marked local groups. Thus $q$ survives.
For two distinct primes in the class over the same rational prime,
one may first use a third prime over another rational prime.
Such primes exist by the ray class field and Chebotarev over $J$,
since the prime ideals of residue degree greater than one have
density zero. Below assume $q\ne w$.

Normalize $x_4,y_4$ to be zero locally at the marked $w$.
Let $\chi$ be the binary character of $q/w$. Take the Kummer
cocycle of $z$ in the permutation module of its 96 embeddings
(one square root per embedding). Send a basis vector at $hH$ to
$h(1,0,0)$ in \eqref{C3}. The map is equivariant, and the image is
a cocycle $(\chi,U,S)$ by the norm identity, so
\begin{equation}
 dU=x\smile\chi,\qquad dS=y\smile U+\gamma\smile\chi. \label{C5}
\end{equation}
On $\Sigma$ the permutation cocycle is a coboundary. In particular
$U$ is locally Kummer there, being a coboundary plus a multiple
of $x$. At the marked $q,w$ the only odd valuation is at $H$,
so the tame inertia value is $(1,0,0)$. Here $U,S$ are unramified
cocycles by the local vanishing of $x,y,\gamma$. Elsewhere outside
$\Sigma$ everything is unramified.

At $q$, $x_4$ is unramified with values in $V$ because $x=0$
there. Choose $\delta\in\mathbb F_2$ so that
\[
 \lambda\big((x_4+U)(\operatorname{Fr}_q)\big)+\delta=0 .
\]
Replace $(U,S)$ by $(U',S')=(U+\delta u,S+\delta\eta)$.
This preserves \eqref{C5}, and
\begin{equation}
 x_{4,q}=x_4+U'+\chi x \label{C6}
\end{equation}
is a four-Selmer lift on $A_q$, where $\chi x$ denotes a
pointwise product. Indeed the action on four-torsion changes
by $(-1)^\chi$. The resulting differential of $x_4$ is
$\chi\smile x$. For the pointwise product
$d(\chi x)=\chi\smile x+x\smile\chi$ over $\F$.
The two terms therefore cancel with $dx_4$ and $dU'$
in \eqref{C6}. At $q$ the
unramified $V$-cocycle in \eqref{C6} is now a coboundary since
$\lambda u(\operatorname{Fr}_q)=1$. At $w$ it is unramified
on a good curve, and on $\Sigma$ the character splits and
$u$ is locally Kummer for $A_w$ there. This last assertion uses
the nonedges from $p$ to $a,b$ and the ramified line at $p$.
At all other places use good unramified conditions.

The same transport works for $y$, sending the basis at $hH$
to $(1,y(h))$ with the affine action on these points. Only the
first two coordinates of the construction are needed. Both
lifts have zero inertia at $q$, proving the ray class assertion.
The correction by $u$ could not simply be omitted. An arbitrary
unramified class on $V$ at $q$ need not lie on the ramified twist
line.
\subsection{Evaluating the pairing}\label{eval}
Write $C=A_w$ and let $R$ be its restriction of scalars back
to $\mathbb Q$ after base change to $\mathbb Q(\sqrt{q/w})$.
Use the sum and second coordinate on its torsion after splitting.
The sum-and-difference isogeny from $A_w\times A_q$ sends
$(x_4,x_{4,q})$ to the two-Selmer cocycle $X=(x,U'+\chi x)$.
Likewise obtain $Y$ with sum $y$. For the first pairing on $R$,
\[
                 B^R_1(X,Y)=b(w)+b(q).
\]
This follows from the isogeny identity \eqref{A9}
at step two. It is important here that we used the actual images
of four-Selmer lifts. We did not assume that arbitrary lifts
through the sum give the same answer.

Choose $d\Gamma=y_4\smile x_4$ with values in $\mu_4$ written
additively, reducing to $\gamma$. Following \cite[Vol.~IV, \S8]{Book}, use local Kummer isotropy, Brauer injectivity and subtraction of
fourth-root Kummer cocycles to kill inertia away from $\Sigma,w$.
At the marked $w$ too the restriction of the primitive is a
cocycle since the two inputs vanish there. Kill its inertia
by the Kummer cocycle of $w$. The discrepancy of the reduction
from $\gamma$ is a quadratic character unramified outside $\Sigma$,
so correct it by the fourth-root Kummer cocycle of a rational
representative supported there. This keeps the marked inertia zero.
The primitive need not vanish on \emph{conjugate} inertia groups at $w$.

The local formula we need is
\begin{equation}
 b(q)+b(w)=\sum_{v=q,w}
       \big(\Gamma(\operatorname{Fr}_v)/2+S'(\operatorname{Fr}_v)\big).
 \label{C7}
\end{equation}
Here the restriction of $\Gamma$ is even at both marked places.
We give the cochain calculation, including the signs. Use
\cite[Definition 3.2]{MS} with the other argument on the left
of the cup.
In sum and second coordinates take the cochain lift
$f=(x_4,\widetilde U'+\chi x_4)$ of $X$ on $R[4]$, with tildes
denoting arbitrary lifts and $\chi$ lifted to zero or one.
Its differential is diagonal, say $(0,2d_0)$. Explicitly the second coordinate satisfies
\[
 2d_0=d\widetilde U'-x_4\smile\chi
       +2(\chi x)\smile\chi+2\chi\smile U'.
\]
Indeed an element with $\chi(g)=1$ sends a second coordinate
to the sum minus that coordinate before the ordinary action.
Expand $\chi(gh)=\chi(g)+\chi(h)-2\chi(g)\chi(h)$ over the integers.
A primitive of $y\smile d_0$ is
\[
 \epsilon=
 \frac{-y_4\smile\widetilde U'-\Gamma\smile\chi+d\widetilde S'}{2}
       +S'\smile\chi+y\smile(\chi U'+U').
\]
The numerator reduces to zero by \eqref{C5}. For the differential use
$d\chi=2\chi\smile\chi$ integrally and
\[
 d(\chi U'+U')=\chi\smile U'+U'\smile\chi+(\chi x)\smile\chi
\]
in binary cochains. These identities give
$d\epsilon=y\smile d_0$. To see the change in cup order,
$K(g,h)=e(d_0(g,h),y(gh))$ has differential
$d_0\smile y+y\smile d_0$. When $d_0=dl$ locally, $K$ differs
from $l\smile y+y\smile l$ by the differential of $e(l(g),y(g))$.
The diagonal pairs against the sum coordinate, which explains
the appearance of $y$ alone. The local invariant is therefore
that of $y\smile l-\epsilon$, with $l$ the diagonal discrepancy
between $f$ and a local lift having the same sum.
At places in $\Sigma$ use split local four-Kummer lifts of $X$
with sum $x_4$. In the local invariant the second coordinate
of that lift replaces $\widetilde U'$. Indeed choose $Z$ to be a local Kummer lift of $U'$ and take the other
coordinate to be $x_4-Z$. A coboundary adjustment ensures
$2Z=U'$ on cochains. Now $\widetilde U'-Z$ is the image of $l$ under $V\hookrightarrow C[4]$, so subtracting
$y\smile l$ effects precisely this substitution.
Kummer isotropy kills
the numerator after this replacement and hence its half by
$H^2(\mu_2)\hookrightarrow H^2(\mu_4)$. It also kills
$y\smile U'$. At good unramified places away from $q,w$ use
unramified lifts with prescribed sum, obtained by lifting the
Frobenius value. There the entire invariant is unramified.

At \emph{both} marked places we need a local four-Kummer lift
with sum exactly $x_4$ so the discrepancy pairs via $y=0$.
\begin{itemize}
\item At $w$ we have $x_4=0$. The unramified $U'$ lifts to a
  four-Kummer cocycle on the good curve $A_q$. Use the
  anti-diagonal inclusion of $A_q$ into $R$.
\item At $q$ the $V$-valued $x_4$ lifts through doubling to a
  four-Kummer cocycle on the good curve $C$. Its diagonal
  inclusion has sum $x_4$ and reduction with second coordinate
  $x_4$. The latter differs from $U'$ by a $V$-coboundary by
  \eqref{C6}. Adjust by a coboundary in the anti-diagonal, lifting
  its degree-zero vector to four-torsion. This preserves the sum.
\end{itemize}
Thus only $\epsilon$ contributes at these two places. At $w$
we have $y_4=0$. At $q$ the term with $y_4$ is unramified,
using an unramified cochain lift of $U'$ on $C$. In both cases
take $\widetilde S'$ unramified. Apart from unramified terms
this leaves $(\Gamma/2+S')\smile\chi$. Pairing an unramified
bit with a ramified quadratic character gives its Frobenius
value, proving \eqref{C7}. No inverse of $\sigma-1$ was used.

Now $\eta(\operatorname{Fr}_q)=\eta(\operatorname{Fr}_w)$ by
the ray condition in Section~\ref{ray}. The contribution of
the local repair in \eqref{C7} is therefore
\[
  \delta\big(\eta(\Fr_q)+\eta(\Fr_w)\big)=0.
\]
We may replace $S'$ by $S$. At either marked prime the last coordinate
of \eqref{C3} is preserved. The Kummer signs over the embeddings with
$\gamma(h)=1$ therefore multiply to the Frobenius sign on a
square root of $P(z)$. This product is a local unit. Thus
\begin{equation}
 (-1)^{S(\operatorname{Fr}_v)}
                          =(P(z)/\mathfrak v)_J,\qquad v=q,w. \label{C8}
\end{equation}
\subsection{Why the relation reverses at the fixed prime}
The restriction $\Gamma/2$ to $G_J$ is a quadratic character.
Indeed $\gamma=0$ there and both lifts have values in $V$, on
which the four-Weil pairing is trivial. Evaluate this character
on the principal idèle $z$ by the
Hilbert product formula \cite[V, Example 5.4]{Milne}.
The places over $\Sigma$ contribute trivially by the local square
conditions. Only $\mathfrak q$ and the places over $w$ can
contribute. At $\mathfrak q,\mathfrak w$ the terms are the two
Frobenius values in \eqref{C7} since the valuations are $1,-1$.

Let $\iota$ be a tame generator at the marked $w$. It acts by
$-1$ on $C[4]$, trivially on $\mu_4$, and
$x_4(\iota)=y_4(\iota)=\Gamma(\iota)=0$. For a place of $J$
over $w$ corresponding to the orbit of $hH$ under $s$,
\begin{equation}
 \frac{\Gamma(h^{-1}\iota h)}{2}
         =e(y(h),x(h))=\gamma(h)+\gamma(h^{-1}). \label{C9}
\end{equation}
Use any lift of $h$ to the absolute group. For the first equality expand $d\Gamma=y_4\smile x_4$ for $k\iota k^{-1}$ and $kk^{-1}$
with $k=h^{-1}$. Inserting $\iota$ negates the transported
$x_4(k^{-1})$ without changing the transported scalar. The difference
is $-2e_4(y_4(k),x_4(k))$, which after halving gives the asserted
bit by invariance of $e$. The second equality is the primitive
equation on $h,h^{-1}$.

At each other place over $w$, $z$ is a unit. Its local factor
is its quadratic residue symbol raised to the bit \eqref{C9}, by
the odd-place Hilbert formula. Multiplying over the orbits
is exactly the symbol of $P(z)P^t(z)$ at $\mathfrak w$, by
taking residue norms to $\mathbb F_w$. Thus the two $\Gamma/2$
terms in \eqref{C7} together replace the forward symbol at $\mathfrak w$
in \eqref{C8} by the reverse one. This proves \eqref{C1}.

For the smaller numerator field, let $L$ be the field of
$(1,0,0)$ in \eqref{C3}. Its eight conjugate points are $(1,v,c)$.
Since $H$ fixes this point, $L\subset J$. Take
$\alpha=N_{J/L}z$. In \eqref{C4} each fibre over a point with $c=1$
multiplies to the corresponding conjugate of $\alpha$. Frobenius
acts there by $v\mapsto\sigma v$, giving two fixed points
and a two-cycle. Taking residue norms gives the claimed three
symbols of $\alpha$. This finishes the proof of Theorem~\ref{symbol}.
\section{Distribution on an individual row}\label{est}
Use the following short character sum hypothesis $C_k$, in
the notation of \cite[\S2.5]{KM}. For some fixed $\delta_k>0$,
any nonprincipal real Dirichlet character of modulus at most
$B^k$ has sum $O(B^{1-\delta_k})$ over any interval of length
at most $B$, uniformly for $B\ge2$.

\begin{theorem}[Conditional distribution]\label{balance}
Under $C_{1728}$ the relative natural densities on $\mathcal R_p$ are
\begin{equation}
 \Pr(r_p=1)=\tfrac12,\qquad
 \Pr(r_p=2)=\tfrac14,\qquad
 \Pr(r_p>2)=\tfrac14. \label{C2}
\end{equation}
The first is unconditional. Under $C_k$ for every fixed $k\ge3$ the
second bit is fair on the survivors even after any fixed
positive-density Frobenius refinement of that set. Thus under
that assumption no fixed Galois extension determines this bit
even up to a set of density zero among the survivors.
\end{theorem}
\begin{proof}
For the forward relation in \eqref{C4}, a pair is asymmetric exactly
when the last bit of \eqref{C9} is one. Among elements of $G$ this
has probability $(3/4)(1/2)=3/8$, by independent $x,y$.
It follows that there are precisely
\[
                       96^2(3/8)/2=1728
\]
unordered pairs with just one direction present. There are no loops.

Fix one kept ray class, its $\mathfrak w$, and its initial sign.
Choose an integral inverse ideal representative $\mathfrak c$
prime to the modulus and $w$. Write $(\pi)=\mathfrak c\mathfrak q$
and $(d)=\mathfrak c\mathfrak w$. Then $z=v\pi/d$ with a unit
$v$ taken from a fixed finite list by residue and sign data.
The reverse symbol in \eqref{C1} is a finite residue test on these
generators since the denominator prime is fixed and its own
embedding is excluded. In the forward symbol $P(v/d)$ gives a
fixed quadratic ray character of $\mathfrak q$ for each choice.
Omit the finitely many primes in the fixed supports. We are left
with precisely the sequences
\[
              \text{finite weight}\ \cdot (P(\pi)/\mathfrak q)_J
\]
of Appendix~\ref{analysis}, with finite residue and sign weights.
Independence of the corrected value from the generator follows
from \eqref{C1}. Neither the nonnormal field nor the reciprocal edges
are covered directly by \cite[Theorem 1]{KM}. The relevant
condition in the appendix is the presence of at least one pair
with just one direction. For the linear estimate \eqref{L7},
write $\pi=a_0+\beta$ along a line parallel to 1. After removing
bad primes and even exponents, the squarefree modulus divides
\[
        \prod_{i\to j,\ j\not\to i}(\beta_j-\beta_i)
\]
for the distinct conjugates of $\beta$ on the retained lines.
In fact each remaining prime has just one colliding unordered
pair and odd multiplicity. The displayed product is a nonzero
rational integer by invariance and integrality. Its absolute value
is $O(B^{1728})$ for conjugates $O(B)$. Enlarge $B$ by a fixed
factor. Thus $C_{1728}$ suffices. The bilinear estimate
\eqref{L8} and prime isolation finish the proof of mean zero
on each kept class. Undoing the constant multiplicity two gives
\eqref{C2} by Theorem~\ref{first}.
For a further fixed Frobenius condition take a common finite
Galois field $M$ containing $N$, the ray class data and the
extra test. On the marked primes of $J$ partition by conjugacy
classes in $\operatorname{Gal}(M/J)$. For a representative $g$
use $J'=M^{\langle g\rangle}$ and count degree-one primes with
Artin symbol $g$ in $M/J'$. Each prime of that class in $J$ has
the same multiplicity $|C_{\operatorname{Gal}(M/J)}(g)|/|\langle
g\rangle|$ by the coset count. Pull the row back along the map
of embeddings to those of $J$ and use the norm to $J$ in the
generator argument. Indeed the fibres multiply to the conjugates
of the norm, and fixed residue tests pull back to finite tests.
The pulled-back relation still has an asymmetric edge and no loop.
The degree can now increase, so use the conjecture for all fixed
exponents.
\end{proof}
\subsection{An unconditional alternative}
One way to prove balance on a given class would be to establish
for each sequence $s$ of Appendix~\ref{analysis} on that class
\[
  \sup_{R<t\le2R}
   \left|\sum_{\substack{R<N\mathfrak n\le t\\
                          \mathfrak d\mid\mathfrak n}}
                  s(\mathfrak n)\right|=o_{\mathfrak d}(R/\log R)
\]
for every fixed squarefree ideal $\mathfrak d$. Indeed use
\eqref{L8a} below with fixed cutoff, partial summation, and
then let the cutoff grow. We can bound the sums with a big
$O$ by the same estimate, but the improvement to little-oh is open.
A different sufficient criterion allows many exceptional character sums.

\begin{theorem}\label{alternative}
Either there are cutoffs $X\to\infty$ along which the three
empirical proportions in \eqref{C2} converge to the displayed values,
or the following holds for some $c>0$. For every fixed
$0<\varepsilon<1$ and \emph{every sufficiently large integer} $L$,
at least $L^{96-\varepsilon}$ distinct pairs $(D,t\bmod D)$,
involving at least $L^{48-\varepsilon}$ distinct odd squarefree
moduli, satisfy
\begin{equation}
 L^{64-\varepsilon}<D\le L^{1729},\qquad
 \left|\sum_{j=1}^L\left(\frac{t+j}{D}\right)\right|
                  >cL/\log L . \label{C10}
\end{equation}
In particular to get infinitely many stops at two it would suffice,
for one such $\varepsilon$ and each $c>0$, to fall below \emph{either}
count at arbitrarily large lengths. This allows exceptional moduli
and requires no uniform power saving.
\end{theorem}
\begin{proof}
Assume the first alternative fails. Since the first proportion
converges to $1/2$, the second must stay a fixed distance from
$1/4$ at every sufficiently large cutoff. Consequently the sum of
$(-1)^{b(q)}$ over survivors through $X$ has absolute value
$\gg X/\log X$ by the first form law and the positive row density.
Take $X=(L(\log L)^{22})^{96}$. Discard the interval through
$2^{-j_0}X$ for a sufficiently large fixed $j_0$, using the prime
number theorem. On some dyadic interval $(R,2R]$ left over, one
of the finitely many prime-ideal sequences in Section~\ref{est} has a
sum of size $\gg R/\log R$, by the multiplicity two. Prime ideals
of higher residue degree contribute $O(\sqrt R)$. Set $B=R^{1/96}$,
so $B\asymp L(\log L)^{22}$.

Insert the log norm weight, which differs from $\log R$ by
$O(1)$ on the primes in question. In the
prime isolation formula \eqref{L8a}
take the divisor cutoff a sufficiently large constant. Some
squarefree divisor from this fixed finite list gives an unweighted
sum on its multiples of magnitude $\gg R/\log R$ up to some
endpoint in the block, by partial summation. The sequence, block
and divisor may vary with $L$. All choices affecting the constants
are finite.
Apply the progression bound \eqref{L8h}
with truncation $(\log B)^{10}$ and $\Delta=c_1/\log B$ for
sufficiently small fixed $c_1>0$. At least $\gg B^{95}/\log B$
lines have a progression sum exceeding $\Delta B/m$ for a step
$m\ll(\log B)^{20}$ coprime to its odd squarefree conductor $D>1$.
Fix one step and one dyadic conductor range $Q\le D<2Q$ retaining
$B^{95-o(1)}$ lines. We have $D\ll B^{1728}=o(L^{1729})$.
Also $D>B^{1/2}$ by complete periods. Along each such line
translate the progression by $mj$ for $1\le j\le L$ and average.
The endpoint cost is at most $2L=o(\Delta B/m)$.
The triangle inequality gives $\gg\Delta B/m$ starting
points on the line satisfying the sum bound of \eqref{C10} after
factoring out the character of $m$. In total there are
$B^{96-o(1)}$ occurrences before removing repetitions.

For a fixed conductor and shift the multiplicity is
$B^{o(1)}(1+B^{96}/Q^2)$ by packing.
Indeed specify the colliding pair over every prime of $D$
in $B^{o(1)}$ ways. For two starting points in the integral
box with those specifications and the same shift, the norm
of the difference is divisible by $D^2$. Both colliding
conjugates agree between the points modulo the chosen prime
in the normal closure. Distinct points are therefore separated
by $\gg Q^{2/96}$ in a box of side $O(B)$.
On the other hand \cite[Theorem 1.3]{Moment}
bounds the number of distinct pairs in the bin satisfying the
sum bound by $B^{o(1)}Q^{3/2}$. Indeed the Jacobi characters are
primitive of cubefree modulus. Use their complete $2l$-th moment
with $l=900$, so that $L^l\ge\sqrt D$, and absorb fixed powers
of divisor functions and logarithms in $B^{o(1)}$. Combining
the bounds gives
\[
 B^{96-o(1)}\le B^{o(1)}(Q^{3/2}+B^{96}/\sqrt Q).
\]
Since $Q\gg B^{1/2}$ this forces $Q\ge B^{64-o(1)}$.
The shift multiplicity is now $B^{o(1)}$, so there are
$B^{96-o(1)}$ distinct pairs. Finally
the conductor multiplicity bound \eqref{L8i}--\eqref{L8j}
gives at most $B^{47+o(1)}$ lines for any one $D\ge B^{48}$.
Thus at least $B^{48-o(1)}$ distinct conductors occur. Passing
back to $L$ proves \eqref{C10}.
\end{proof}
The moment bound permits the second alternative at large
conductors. This leaves both unconditional infinitude at $181$
and the full individual distribution open.
\section{A numerical check using one theta series}\label{data}

For $13,137,181$ we enumerated all $4500$ primes in $\PP_3$
up to $200000$. Using only two-descent, test the three pair
dimensions at $-13q,-137q,-181q$ for the pattern $(2,2,0)$.
There are $567$ matches. Computing the rank of the first Cassels
pairing on these planes gives $279$ nonzero forms. We can check
these labels and investigate higher indices by a second calculation.

\subsection{The coefficient and the extra input}
Here is the definition of $c(n)$ from \cite[\S5]{Codes}.
Let $B=(-1,-431)_{\Q}$, ramified at $431,\infty$, with generators
$i,j$ of squares $-1,-431$ and $ij=-ji$. Use the maximal order
\[
 O=\langle 1,i,(1+j)/2,i(1+j)/2\rangle_{\Z}
\]
(closed under multiplication and of reduced discriminant 431).
For representatives $I_s$ of the right ideal classes let $O_s$
be their left orders and $w_s=|O_s^\times|/2$.
On functions on the classes use the Hecke operator summing over
right subideals of relative norm $l$. Let $f=(f_s)$ be the primitive
integral eigenfunction for $E$ with value 3 at the unique class
of weight 3. Define, with $B^0$ the trace-zero space,
\begin{equation}\label{eq:form}
 \sum_{n\ge1} c(n)e^{2\pi i n z}=\frac12\sum_s\frac{f_s}{w_s}
       \sum_{v\in(\Z+2O_s)\cap B^0}e^{2\pi i z\,\nr(v)} .
\end{equation}
Take the common eigenspace for $T_2=-1$ and $T_3=3$.
The count uses the 37 classes constructed by
enumerating right ideals of small prime norm and testing
equivalence by norm one in the multiplier lattice. Its norm
is scaled by the ratio of ideal norms. In that lattice the
number of representations of $\ell$ divided by $2w_t$ gives
the entry at $(s,t)$ for multipliers taking $I_t$ into $I_s$.
The two eigenspace dimensions in succession are two and one.
The supplement checks $\sum 1/w_s=430/12$ and $w_s\mid f_s$.
In the ternary lattice, complete the square in the first
variable and take just one of the opposite nonzero roots modulo
431. This counts one vector per pair $\{v,-v\}$. A second
completion of squares leaves a test for integer roots, with the
original congruences imposed.

For a set $U$ of $2s$ vertices with exactly one in $\PP_3$,
put $n=\prod U$. The additional comparison used for interpretation
is \cite[\S\S5--6 and Appendix A]{Codes}
\begin{equation}\label{valuation}
 2v_2(c(n))=2s+\ell_{\Z_2}\Sel_{2^\infty}(E_{-n}/\Q).
\end{equation}
Both sides allow infinity. For two vertices in $\PP_1$ use
$n=3\prod U$ in the same comparison. The auxiliary prime 3 acts
by a three-cycle with zero local cohomology. The theorems above
are independent of \eqref{valuation}. With this input the pair
edge bit is $c(n)/2\bmod 2$, and on a plane a finite $r$ gives
$v_2(c(n))=s+r$. Indeed the length is $2r$ by \eqref{A3}.
Survival past every index forces infinite length since each
$F_j$ supplies two independent lifts of order $2^j$. In particular
the nonedge assignments of Theorem~\ref{history} correspond to
$v_2(c(abPq))=H+1+r_{ab}$.

\subsection{One fixed row}
The pair coefficient tests recover the same row. The first
pairing bit agrees prime by prime with $c(13\cdot137\cdot181q)/8$
modulo two. The entries below are counts by $v_2(c)-2$, keeping
zeros separate. For $q=367,487,47$ the coefficients are
$8,-208,32$ respectively. The two entries at six occur at
$10771,102811$ with coefficients $-256,768$.

\begin{center}
\begin{tabular}{rrrrrrrrr}
\toprule
$X$ & Size & 1 & 2 & 3 & 4 & 5 & 6 & Zero\\
\midrule
$10\,000$ & 47 & 27 & 10 & 6 & 2 & 1 & 0 & 1\\
$50\,000$ & 155 & 76 & 44 & 13 & 12 & 4 & 1 & 5\\
$100\,000$ & 289 & 142 & 84 & 25 & 20 & 8 & 1 & 9\\
$200\,000$ & 567 & 279 & 160 & 67 & 29 & 14 & 2 & 16\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Two readings at once}
For $c_b=c(13\cdot137\cdot bq)$ with $b=193,317$ the common
edge is $137,q$. Both other vertices in each reading are isolated.
Here are all nine pairs of values $v_2(c_b)-2$ from one to three,
already with four factors. The existence theorem at height three
uses more factors and gives positive upper density.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$q$ & $c_{193}$ & $c_{317}$ & $v_2(c_{193})-2$ & $v_2(c_{317})-2$\\
\midrule
787 & $-56$ & $-56$ & 1 & 1\\
271 & $-56$ & $48$ & 1 & 2\\
71 & $-40$ & $-32$ & 1 & 3\\
2843 & $-80$ & $-8$ & 2 & 1\\
2879 & $-112$ & $-16$ & 2 & 2\\
5419 & $368$ & $-32$ & 2 & 3\\
8563 & $160$ & $-8$ & 3 & 1\\
19927 & $32$ & $48$ & 3 & 2\\
1567 & $32$ & $-96$ & 3 & 3\\
\bottomrule
\end{tabular}
\end{center}
These counts test the predictions on finite sets. They do not
establish a prime density or determine a rank from a zero coefficient.
\appendix
\section{Prime sums for a directed relation}\label{analysis}

We supply the analytic argument for Theorems~\ref{balance} and
\ref{alternative}. This appendix adapts the author's proof in
\cite[Vol.~IV, \S8]{Book}, retaining the details of the linear
and bilinear estimates and the fixed-divisor sieve. The underlying
method of separating the two kinds of sums is due to
Friedlander, Iwaniec, Mazur and Rubin \cite{FIMR}, with the
spin formulation of \cite{KM}. Here the number field need
not be normal and the relation may have reciprocal edges.

Let $J$ have degree $n$ and normal closure contained in $M$,
a fixed Galois extension of $\Q$. Fix a Galois-invariant
loopless directed relation on its embeddings with $k$ unordered
pairs having exactly one direction, $k\ge1$. With $i_0$ the
distinguished embedding, set $P(\pi)=\prod_{i_0\to j}\pi_j$,
where $\pi_j$ is conjugate $j$ of $\pi$. The row is stable
under $\Gal(M/J)$, so $P(\pi)\in J$. On degree-one prime ideals
in a fixed ideal class consider
\begin{equation}\label{L6}
 w(\pi)(P(\pi)/\mathfrak p)_J,\qquad
                 (\pi)=\mathfrak c\mathfrak p,
\end{equation}
where $\mathfrak c$ is a fixed integral inverse representative.
Here $w$ is bounded and determined by fixed residues and signs.
Assume the value is independent of the generator, as proved in
\eqref{C1} for our application. We prove a power saving over primes
under $C_k$. For $k<3$ one may instead assume $C_3$.
Use a fixed finite set \(S\) of rational primes containing 2,
the ramified primes and all fixed supports and moduli. Count ideals
prime to \(S\). Whenever \(\mathfrak c\mathfrak a\) is principal,
extend \eqref{L6} to \(\mathfrak a\) by averaging over its generators
\(\pi\) modulo squares of units, using zero off that class.
The weights may be taken invariant under squares of units by
averaging over their finite image in the residue and sign data.
This leaves the required prime values unchanged by \eqref{C1}, since
\(P\) carries squares to squares. Use the symbol zero at common
factors. Write \(s(\mathfrak a)\) for this bounded sequence.

\subsection{Linear sums}

On a dyadic norm interval \([X,2X]\) write \(B=X^{1/n}\).
We prove, uniformly over subintervals and integral ideals \(\mathfrak d\)
of norm \(\le B^\kappa\), for sufficiently small fixed \(\kappa>0\),
\begin{equation}
   \sum_{\mathfrak d\mid\mathfrak a}s(\mathfrak a)
            \ll X B^{-\epsilon_0},\qquad \epsilon_0>2\kappa .
 \label{L7}
\end{equation}
Constants and positive exponents below may depend on the fixed data.
Generators can be counted once per unit-square orbit in a box of
side \(O(B)\) in a fixed integral basis beginning with 1. Along lines
parallel to 1 the domain consists of boundedly many intervals.
Here is one justification. Choose the representative of least Euclidean
length in the Minkowski embedding, breaking ties lexicographically.
The logarithmic unit lattice for squared units balances all absolute
values to within constant factors of \(B\). Hence for a minimal
representative each is \(O(B)\) and, by the norm, also \(\gg B\).
Inside these bounds only finitely many unit multipliers can compete.
The comparisons, sign restrictions and norm cut are polynomial
inequalities of bounded degree on each line.

Write \(\pi=a+\beta\) with the first coordinate removed from
\(\beta\). Discard \(\beta\)'s with coincident conjugates at cost
\(O(B^{n-2})\) such lines. Modulo \(\mathfrak a\) replace \(P(\pi)\)
by
\[
 c(\beta)=\prod_{i_0\to j}(\beta_j-\beta_{i_0}),\qquad
 D(\beta)=N_{J/\mathbb Q}c(\beta)=\prod_{i\to j}(\beta_j-\beta_i).
\]
The congruence follows from the polynomial expansion in \(\pi\)
with integral coefficients in \(J\). By quadratic reciprocity the
symbol becomes \((\pi/(c(\beta))_{S^c})_J\) up to a factor fixed
on each line and each of finitely many residue and sign classes.
In fact \((\pi)_{S^c}=\mathfrak a\) and the missing local Hilbert
symbols are fixed once the local square classes of \(\pi\) at \(S\)
are fixed. Common factors give zero on both sides.

Call a prime \(\ell\notin S\) bad for this line if, at a chosen
place of \(M\) over it, two distinct unordered pairs of conjugates
collide modulo the place. This is independent of the chosen place.
Increase \(S\) by fixed primes as necessary. For a good prime
dividing \(D(\beta)\) just one unordered pair collides. Frobenius
preserves the pair. If it exchanges the two indices, the common
residue still lies in \(\mathbb F_\ell\). Thus the local factor
away from the forbidden residue \(a=-\beta_i\bmod\ell\) is the
Legendre symbol of \(a+\beta_i\) to the power \(v_\ell(D(\beta))\).
This follows by taking residue norms, including degree two in
the exchanged case. At the forbidden residue it is zero.
An even exponent therefore gives only an exclusion.

Here are two exceptional-set estimates. Write \(m=n-1\).
In the estimates \(\tau>0\) is small and fixed later.

\begin{enumerate}
\item Outside \(O(B^{m-\tau/2})\) lines the product of the distinct
   bad primes is at most \(B^\tau\). Indeed the index form
   \(F=\prod_{i<j}(\beta_i-\beta_j)/\sqrt{\operatorname{disc}J}\)
   is an integral polynomial up to sign by the change-of-basis
   determinant. Its linear factors over \(M\) are pairwise
   nonproportional on the complement of 1. Choose a primitive
   integral direction nonzero on each and use it as last coordinate.
   Bad primes divide both \(F\) and its last derivative. The
   resultant in the other variables is nonzero and the leading
   coefficient is a nonzero constant. Thus there are
   \(O(\ell^{m-2})\) bad residues modulo \(\ell\). For
   \(B^\tau<\ell\le B\) sum this bound by boxes. For \(\ell>B\)
   each nonzero resultant value has \(O(1)\) such prime factors
   and each allows \(O(1)\) last coordinates. Zero resultant
   values cost \(O(B^{m-1})\) lines by the polynomial zero bound.
   If all bad primes are small but their product is too large,
   select a squarefree divisor in \((B^\tau,B^{2\tau}]\).
   Summing \(O(B^m C^{\omega(d)}/d^2)\) for these divisors proves
   the estimate for \(2\tau<1\).

\item Outside \(O(B^{m-\epsilon_1})\) lines there is a good prime
   of \emph{odd} exponent in \(D(\beta)\) not dividing \(N\mathfrak d\).
   Otherwise, after the first exclusion, \(D(\beta)=d z^2\)
   for a signed squarefree integer \(|d|\ll B^{\tau+\kappa}\).
   For fixed \(d\) apply the square sieve using completely split
   primes in \(M\) in \([B^{1/4},2B^{1/4}]\), omitting divisors
   of \(d\). There are \(\gg B^{1/4}/\log B\) by Chebotarev.
   For a nonzero square \(dD(\beta)\) all but \(O(1)\) of the
   corresponding symbols equal one. Bound the count by summing
   the square of their sum over the full box and dividing by a
   constant times the squared number of primes. The diagonal
   costs \(O(B^{m-1/4}\log B)\). At a split prime the complete
   character average is \(O(\ell^{-1/2})\). To see this, restore
   the translation coordinate, making the \(n\) conjugates
   independent variables over \(\mathbb F_\ell\). Hold all but
   the endpoints of one asymmetric edge fixed. The remaining
   sum has kernel \((\frac{x-y}{\ell})\) between two bounded
   weights. Its operator norm is \(\sqrt\ell\) by quadratic
   character orthogonality. For two distinct primes the complete
   averages multiply. Partitioning the box modulo their product
   costs another \(O(B^{m-1/2})\) per normalised average.
   This proves the claimed saving for \(\tau+\kappa<1/8\).

\end{enumerate}
On the remaining lines, restrict \(a\) to progressions modulo
a fixed integer times the product of bad primes and \(N\mathfrak d\),
using the least common multiple. This fixes the ideal divisibility
test \(\pi\in\mathfrak c\mathfrak d\) and the bad local factors,
which depend only on residues. Absorb the fixed support of
\(\mathfrak c\) into the fixed integer. By the Chinese remainder
the good odd-exponent factors away from this modulus form one
shifted nonprincipal real character with modulus
$\ll B^k$. Indeed every good prime of odd exponent
must arise from a single asymmetric pair, so the modulus divides
the product of the $k$ oriented differences at those pairs.
That product is a nonzero rational integer by Galois invariance. Expand the good even-exponent
exclusions by inclusion-exclusion, at cost \(B^{o(1)}\) terms.
Each resulting progression still has step coprime to this character
modulus. Its affine argument becomes a shift after factoring out
the step. Apply $C_k$ with \(k\) as above and a constant multiple
of \(B\). The bound per line is
\(O(B^{1-\delta_k+\tau+\kappa+o(1)})\).
Choose \(\tau<\min(1/32,\delta_k/4)\), then \(\kappa\) sufficiently
small compared with \(\tau\). The exceptional lines have trivial
bound \(O(B)\) each, proving \eqref{L7}.

\subsection{Bilinear sums and prime isolation}

Take dyadic norms \(M_1\le M_2\), \(M_1M_2\asymp X\)
and \(M_1\ge B^{\kappa/2}\). We claim unconditionally that
\begin{equation}
 \sum_{\mathfrak a,\mathfrak b}
   a_{\mathfrak a} b_{\mathfrak b}\,s(\mathfrak a\mathfrak b)
              \ll X^{1-\epsilon_2} \label{L8}
\end{equation}
for weights bounded by fixed powers of divisor functions and logarithms.
The extension field denoted by \(M\) remains fixed.

Partition by ordinary ideal classes. Choose generators \(\alpha,\beta\)
of the two ideals times fixed inverse representatives. Include the
supports of all these representatives in \(S\) from the start, excluding
only finitely many target primes. Choose generators of size
\(O(M_i^{1/n})\) in all coordinates as above. The generators for
the product in the sum defining \(s\) are
\(\xi\alpha\beta\) modulo unit squares for finitely many fixed
\(\xi\), all units away from \(S\). Partition by fixed local data of
the generators at \(S\), including signs. Multiplicativity separates
all factors except
\[
       (P(\beta)/\mathfrak a)_J\ (P(\alpha)/\mathfrak b)_J .
\]
By reciprocity the second factor can be replaced by
\((P^t(\beta)/\mathfrak a)_J\) up to fixed local signs, where \(P^t\)
uses the transposed relation. For each orbit of directed pairs,
work over the fixed field of the stabiliser of a representative
pair. The two projections give embeddings of \(J\). The norm of
the second copy of \(\beta\) to the first copy is the product for
that orbit. The norm identity for residue symbols upstairs,
quadratic reciprocity there and projection to the other copy give
the assertion, including simultaneous zeros at common divisors.
This argument needs no automorphism of \(J\) realising that orbit.

The cross term is therefore a multiplicative function
\(K_{\mathfrak a}(\beta)\), periodic modulo \(N\mathfrak a\)
in all coordinates, including its zeros. If a rational prime
divides \(N\mathfrak a\) exactly once, the corresponding character
on units is nontrivial. Indeed the unique distinguished index over
this prime is fixed by Frobenius. The factors in its row and column
are norms from the other Frobenius orbits, with an odd multiplicity
on at least one orbit by asymmetry and transitivity. The residue
algebra is a product of finite fields and the norms are surjective.
The period assertion can also be seen from these residue algebras
at arbitrary primes of the ideal, since only reduction modulo each
rational prime is used.

For detail on the bilinear saving, raise the inner sum over \(\beta\)
to a fixed power \(k_0>4n\), using Hölder in \(\mathfrak a\).
The products \(z=\beta_1\cdots\beta_{k_0}\) lie in a box of side
\(O(H)\) where \(H=M_2^{k_0/n}\), with coefficients \(O(X^{o(1)})\).
Indeed the factorizations of \((z)\) give this bound by the divisor
estimate and there is one chosen generator per ideal.
Cauchy--Schwarz in \(z\), enlarging the unweighted second moment
to the whole integral box, gives for the original sum \(S'\)
\[
 |S'|^{2k_0}\ll X^{o(1)} M_1^{2k_0-2} M_2^{k_0}
 \sum_{\mathfrak a,\mathfrak a'}
 \left|\sum_{z\ {\rm in\ box}}
   K_{\mathfrak a}(z)K_{\mathfrak a'}(z)\right| .
\]
If \(N(\mathfrak a\mathfrak a')\) has a prime dividing exactly
once, the complete average vanishes by the preceding observation.
Box completion costs \(O(H^n M_1^2/H)\) per pair. Otherwise
that norm is squarefull. There are \(O(M_1^{1+o(1)})\) such pairs
by writing squarefull integers as \(u^2v^3\) and bounding ideal
divisors. Their trivial bound \(O(H^n)\) proves \eqref{L8}.
A product interval cutoff costs only a logarithm. For instance
insert the truncated Perron integral for each half-integer
endpoint at real part \(1/\log X\) and height \(X^4\).
The norm products are integers at distance at least \(1/2\) from
the endpoint, so the truncation error per term is \(O(X^{-3})\)
on this dyadic range. The imaginary powers separate.

Finally on ideals let \(1\) be the constant function, \(\mu\)
the Möbius function and \(\Lambda=\mu*\log N\).
Split \(\mu,\Lambda\) at \(U=B^{\kappa/2}\), with subscripts
\(s,l\) for the two pieces. The convolution identity
\[
 \Lambda=\Lambda_s+\mu_s*\log N-\mu_s*1*\Lambda_s
                         +(\mu_l*1)*\Lambda_l
\]
follows from \(1*\Lambda=\log N\).
Use \eqref{L7} and partial summation for the middle terms since the small
product has norm at most \(B^\kappa\), and \eqref{L8} on dyadic blocks
of the last term. Dyadic endpoints can shorten these intervals or
halve the lower bound for \(M_1\), without changing the savings.
Prime powers and prime ideals of higher residue degree contribute
\(O(X^{1/2}\log^2 X)\). Removing the logarithm and summing dyadically
proves cancellation with a power saving for \eqref{L6}.
Only the linear estimate uses the short character sum hypothesis.
\subsection{A fixed-divisor test for prime spins}

The conditional proof uses a power saving in \eqref{L7}. We can isolate the part of that estimate still needed for the prime law.
For each \emph{fixed} divisor it suffices to improve a bound
\(O(R/\log R)\) to little-oh. The rate may depend on the divisor.

Fix one field and one sequence \(s\) from
the construction of \eqref{L6}, including the
class and residue restrictions. Denote the field by \(F\), its degree
by \(n\), and ideal norm by \(N\). Put \(a=s\xi\) for \emph{any}
completely multiplicative ideal weight \(|\xi|\le1\). Write
\[
 S_{\mathfrak d}(R,t)=
 \sum_{\substack{R<N\mathfrak n\le t\\\mathfrak d\mid\mathfrak n}}
        a(\mathfrak n)\log N\mathfrak n,\qquad
 P(R,t)=\sum_{R<N\mathfrak p\le t}a(\mathfrak p)\log N\mathfrak p ,
\]
where \(\mathfrak p\) runs over prime ideals.

\begin{theorem}[Prime isolation with a summable divisor tail]\label{th:spin-tail}
There are constants \(C,\eta,\epsilon>0\) depending only on the fixed
data such that for \(R\) sufficiently large, \(R<t\le2R\) and
\(1\le U,D\le R^\eta\),
\begin{equation}
 \begin{split}
 \sum_{D\le N\mathfrak d<2D}|S_{\mathfrak d}(R,t)|
    &\ll R\,(\log(2D))^C/\sqrt D,\\
 P(R,t)&=\sum_{N\mathfrak d\le U}\mu(\mathfrak d) S_{\mathfrak d}(R,t)
     +O\left(R\,\frac{(\log(2U))^C}{\sqrt U}+R^{1-\epsilon}\right).
 \end{split} \label{L8a}
\end{equation}
The first bound uses a common endpoint \(t\). Both are uniform in
\(\xi\). The theorem uses neither \eqref{L7} nor $C_k$.
\end{theorem}

The method of \cite[Proposition 5.2]{FIMR}
takes power estimates on congruence sums and bilinear sums and gives
a power estimate on primes. Here the aim is to leave just the small
divisors in the main term. When the short factor has norm \(M\),
a loss of \(\log R\) instead of \(\log(2M)\) would prevent us from
taking \(U\) fixed. We pay for the prime weight by an upper-bound
sieve on the \emph{long} generators after squaring.

\subsection{The short factor}

Take \(V_0=R^{1/(200n)}\). For dyadic norms
\(N\mathfrak a\asymp M,\ N\mathfrak b\asymp B\), with
\(1\le M\le 4V_0^2\), \(MB\asymp R\), consider
\[
 \sum_{R<N(\mathfrak a\mathfrak b)\le t}
     u_{\mathfrak a} v_{\mathfrak b}\, a(\mathfrak a\mathfrak b).
\]
Here the dyadic ranges are contained in \([M,2M)\) and
\([B,2B)\) respectively and may be shortened.
Allow \(u_{\mathfrak a}\) bounded by a fixed power of the ideal
divisor function times a fixed power of \(\log(2M)\), and either
\(|v_{\mathfrak b}|\le1\) or \(|v_{\mathfrak b}|\le\Lambda(\mathfrak b)\).
We claim a bound
\begin{equation}
                  \ll R\,(\log(2M))^C/\sqrt M . \label{L8b}
\end{equation}
In this estimate \(C\) can also depend on the fixed coefficient powers.

Use the class and local partitions and reciprocity of
the bilinear calculation.
All factors except \(K_{\mathfrak a}(\beta)\) enter one or the other
coefficient, including the two factors of \(\xi\).
Here \((\beta)=\mathfrak c\mathfrak b\) with a fixed inverse class
representative supported over the fixed set of primes. The chosen
generators for different \(\mathfrak b\) are distinct lattice points
in an integral coordinate box of side \(O(B^{1/n})\).
Two properties are essential. The kernel is bounded by one and
periodic modulo \(N\mathfrak a\) in each coordinate. The product
\(K_{\mathfrak a}\overline{K_{\mathfrak a'}}\) has complete mean
zero modulo \(H=N(\mathfrak a\mathfrak a')\) unless \(H\) is
squarefull. In fact at a rational prime of exponent one the asymmetric
edge gives a nontrivial quadratic character in one residue-field
coordinate, and the other kernel is constant at that prime.

The number of squarefull pairs, counted with
\(|u_{\mathfrak a}u_{\mathfrak a'}|\), is
\(O(M(\log(2M))^C)\). For fixed norm product \(j\) the weight is
at most \((\log(2M))^C\tau_c(j)\) for some fixed \(c\), by ideal
factorisation above each rational prime. Write \(j=u^2v^3\)
and use \(\tau_c(u^2v^3)\le\tau_{c'}(u)\tau_{c'}(v)\)
with a larger fixed index. Indeed one can divide an ordered
decomposition of twice an exponent into two ordered decompositions
of that exponent, and likewise for three. Fixed powers of divisor
functions are also bounded by a higher divisor function, by common
refinement. Now use \(\sum_{u\le Y}\tau_{c'}(u)\ll Y(1+\log Y)^{c'-1}\)
and \(\sum_v\tau_{c'}(v)v^{-3/2}<\infty\).

\subsection{Keeping the logarithm on prime ideals}

For the unweighted case use the entire box with weight one.
For the prime case discard powers of exponent at least two at a
cost \(O(M(\log(2M))^C\sqrt B(\log B)^2)\), within \eqref{L8b}.
We need a nonnegative weight \(w(\beta)\) on the box, at least
one on the selected prime generators, with
\begin{equation}
 \sum_\beta w(\beta)\ll B\,\frac{(\log(2M))^C}{\log R},\qquad
 \left|\sum_\beta w(\beta) K_{\mathfrak a}(\beta)
                   \overline{K_{\mathfrak a'}(\beta)}\right|
       \ll B^{1-1/n} M^2 Z^6 \label{L8c}
\end{equation}
for nonsquarefull \(H\), where \(Z=R^{1/(25n)}\).
For weight one the corresponding bounds are \(O(B)\) and
\(O(B^{1-1/n} M^2)\), by tiling with complete periods.

Take the divisor-closed set \(\mathcal D\) of squarefree ideals of
norm at most \(Z\), supported outside the fixed primes and above
rational primes greater than the upper endpoint of the short range.
Write \(\phi(\mathfrak l)=|(\mathcal O_F/\mathfrak l)^\times|\)
with value one at the unit ideal. Put
\[
 G=\sum_{\mathfrak l\in\mathcal D}1/\phi(\mathfrak l),\qquad
 \sum_{\substack{\mathfrak d\in\mathcal D\\\mathfrak l\mid\mathfrak d}}
       \frac{\lambda_{\mathfrak d}}{N\mathfrak d}
        =\frac{\mu(\mathfrak l)}{\phi(\mathfrak l)G}
       \quad(\mathfrak l\in\mathcal D).
\]
Möbius inversion gives \(\lambda_1=1\) and
\(|\lambda_{\mathfrak d}|\le N\mathfrak d\). The Selberg square
\[
          w(\beta)=\left(\sum_{\mathfrak d\in\mathcal D,\ \beta\in\mathfrak d}
                                \lambda_{\mathfrak d}\right)^2
\]
equals one on the required generators since \(N\mathfrak b>Z\)
and we excluded the support of \(\mathfrak c\).

For completeness \(G\gg\log Z/(\log(2M))^C\).
The reciprocal norm sum up to \(Z\) is \(\gg\log Z\).
Already principal ideals give this by counting generators in dilates
of a fixed archimedean box away from the coordinate hyperplanes.
Choose geometrically separated scales so the norm ranges are disjoint.
The unit ratios in each box belong to a fixed finite set. Removing
all prime ideals above the excluded primes costs at most their Euler
product, \(O((\log(2M))^C)\) by the rational Mertens bound and the
fixed degree. Group the remaining ideals by their radical and sum
all powers of its primes. The weight of one radical \(\mathfrak l\)
is then at most \(1/\phi(\mathfrak l)\).

On expanding the square, membership in
\(\mathfrak j=[\mathfrak d,\mathfrak e]\) has density \(1/N\mathfrak j\)
and period \(N\mathfrak j\le Z^2\) in each integral coordinate.
The main coefficient for the first sum of \eqref{L8c} is
\[
 \sum_{\mathfrak d,\mathfrak e}
    \frac{\lambda_{\mathfrak d}\lambda_{\mathfrak e}}
         {N[\mathfrak d,\mathfrak e]}
 =\sum_{\mathfrak l\in\mathcal D}\phi(\mathfrak l)
      \left(\sum_{\mathfrak l\mid\mathfrak d}
                \frac{\lambda_{\mathfrak d}}{N\mathfrak d}\right)^2
 =1/G
\]
by expanding the norm of the gcd. In the second sum the main
coefficient is zero term by term since \(N\mathfrak j\) is coprime
to \(H\). Tile the box with periods of side at most \(O(M^2 Z^2)\).
The boundary costs \(O(B^{1-1/n}M^2 Z^2)\) per pair of divisors.
There are \(O_F(Z)\) ideals up to norm \(Z\), by the same balanced
generator boxes in finitely many classes. Summing the absolute
weights costs at most \(O_F(Z^4)\). This proves \eqref{L8c}.

To impose the product interval without a loss in \(R\), order the
short ideals by norm, breaking ties arbitrarily. Each long generator
selects an interval in this list. Pad the list to a power of two and
write any interval as at most two binary blocks at each depth. Its
squared sum is bounded by \(O(\log(2M))\) times the sum of squared
sums over \emph{all} blocks of this tree. At each depth every ordered
pair of short ideals occurs together at most once. Apply \eqref{L8c}
after expanding these block squares. With the prime weight,
\[
 \sum_\beta w(\beta)
     \max_{\mathcal I}
     \left|\sum_{\mathfrak a\in\mathcal I}
                  u_{\mathfrak a} K_{\mathfrak a}(\beta)\right|^2
       \ll \frac{BM(\log(2M))^C}{\log R}.
\]
Indeed the squarefull pairs use the first bound of \eqref{L8c}. All other
pairs together contribute
\[
 O(B^{1-1/n}M^4 Z^6(\log(2M))^C),
\]
which is absorbed
since \(M\le4R^{1/(100n)}\) and \(B\asymp R/M\). With weight one
the bound is \(BM(\log(2M))^C\). Cauchy--Schwarz over the long ideals
now gives \eqref{L8b}. In the prime case use
\(\sum_{N\mathfrak b\asymp B}\Lambda(\mathfrak b)\ll_F B\)
by the rational Chebyshev bound and pay at most \(\log(2R)\)
in the second moment. This is precisely the factor saved in \eqref{L8c}.

\subsection{Two uses of the short-factor estimate}

\paragraph{Proof of \eqref{L8a}.} In the first sum choose phases on the divisors
of norm in \([D,2D)\) to turn the sum of absolute values into
one sum. Call these coefficients \(u\), zero elsewhere. The weight
on \(\mathfrak n\) is
\[
           (u*1)\log N=(u\log N)*1+u*1*\Lambda .
\]
Here \(*\) denotes ideal convolution and plain products are pointwise.
Apply \eqref{L8b} to the first term. In the second, for
\(N\mathfrak l\le V_0\) in the \(\Lambda\)-variable combine
\(\mathfrak d\mathfrak l\) as the short factor. Its coefficient
is bounded by the logarithm of its norm since \(1*\Lambda=\log N\).
Its norm lies between \(D\) and \(2DV_0\). For \(N\mathfrak l>V_0\),
use \(u*1\) as the short coefficient when its argument has norm at
most \(V_0\). It is divisor bounded and the long weight is now
\(\Lambda\). In both uses of \eqref{L8b} sum the geometric tail
\[
 \sum_{j\ge0}\frac{(\log(2^{j+1}D))^C}{\sqrt{2^jD}}
                    \ll \frac{(\log(2D))^C}{\sqrt D}.
\]
When both variables exceed \(V_0\), \eqref{L8} saves a fixed power after
dyadic partition and the product cutoff. Its proof works for a
lower endpoint \(R^{1/(200n)}\) since the exponent of the inner
moment can be any fixed integer greater than \(4n\). This last cost
is \(O(R^{1-\epsilon})\) for some fixed \(\epsilon>0\). Take
\(0<\eta<\min(1/(200n),\epsilon)\) to absorb it in the first
bound of \eqref{L8a}.

For the second assertion put \(\mu_U=\mu\,\mathbf1_{N\le U}\) and
\(\Lambda_V=\Lambda\,\mathbf1_{N\le V_0}\). On norms above \(R\)
there is an exact identity
\begin{equation}
 \Lambda-(\mu_U*1)\log N
   = ((\mu-\mu_U)*1)*(\Lambda-\Lambda_V)
                       - (\mu_U*\Lambda_V)_{>U}*1 . \label{L8d}
\end{equation}
Indeed distribute \(\log N\) over convolution as before and use
\(\mu*\Lambda=-\mu\log N\), obtained by differentiating
\(\mu*1=\mathbf1_{\mathfrak n=1}\) in this sense. The term
\(\Lambda_V\) alone vanishes here. Below or at \(U\) the two
truncated factors of \(\mu_U*\Lambda_V\) give the full convolution,
so these terms cancel.

In the first convolution on the right, the first factor vanishes
up to \(U\) and is divisor bounded. The second vanishes up to
\(V_0\). Apply \eqref{L8b} up to \(V_0\) in the first variable, then \eqref{L8}.
In the last convolution the first variable lies in \((U,UV_0]\)
and its coefficient is at most its log norm in absolute value.
Apply \eqref{L8b} again. The same geometric sum starting at \(U\)
gives the second bound of \eqref{L8a} after removing higher prime powers.
\subsection{Progressions for a fixed divisor}
Return to the linear sum with $\mathfrak d$ fixed. Use $B=R^{1/n}$
and write $q_\beta$, or simply $q$ in the remainder of this
appendix, for the squarefree conductor of the shifted character
after excluding the fixed support and primes dividing $N\mathfrak d$.
This $q$ is denoted by $D$ in Theorem~\ref{alternative}.
Put $T=(\log B)^{10}$ and discard lines on which the product of
bad primes exceeds $T$. The first
exceptional-set estimate with \(B^\tau=T\) costs
\(O(B^n T^{-1/2})\) in the sum. This holds also for the logarithmic
choice, by summing \(C^{\omega(d)}/d^2\) above \(T\) and using the
same resultant bound for primes bigger than \(B\). The second
exceptional-set estimate discards \(q=1\) at power cost, using any
small fixed power cutoff majorising \(T\).

For each remaining line write \(E_\beta\) for the squarefree product
of good primes of positive even exponent outside the fixed support.
In inclusion-exclusion keep \(e\mid E_\beta\) up to \(T\).
For a given \(e\) only one residue modulo \(e\) is excluded at all
its prime factors simultaneously. Its term therefore costs
\(O(B/e+1)\) before cancellation. For squarefree \(e\le B\),
\[
 \#\{\beta:e\mid E_\beta\}
   \ll B^{n-1} C^{\omega(e)}/e .
\]
Indeed the nonzero index form has bounded degree and at most
\(C\ell^{n-2}\) zeros modulo \(\ell\) outside fixed primes. Use
the Chinese remainder theorem and count full or partial boxes.
The terms \(e>B\) and all the \(+1\)'s cost \(B^{n-1+o(1)}\)
by the divisor bound on \(D(\beta)\). Thus truncation costs
\(O(B^n T^{-1/2}+B^{n-1+o(1)})\), and importantly
\begin{equation}
             \sum_\beta\sum_{e\mid E_\beta,\ e\le T}1/e
                         \ll B^{n-1}. \label{L8g}
\end{equation}

Let \(L_\beta\ll_{\mathfrak d} T\) be the product of the bad
primes outside the fixed support times a fixed modulus for the
remaining local conditions. For each retained \(e\) the sum splits
into \(O(L_\beta)\) boundedly weighted progressions of step
\(m=eL_\beta\), prime to \(q\), over intervals inside \([-CB,CB]\).
This includes the bounded number of intervals from the archimedean
conditions. If all the progression sums on a line are at most
\(\Delta B/m\) in absolute value, the retained contribution is
\(\ll\Delta B\sum_{e\mid E_\beta,e\le T}1/e\). On any exceptional
line we may bound the original sum by \(O(B)\). Hence the total
over any set of lines is bounded in absolute value, even with
independent phases on the lines, by
\begin{equation}
 \ll B^n(T^{-1/2}+\Delta)+B^{n-1+o(1)}
       +B\,\#\{\beta:\text{some progression exceeds }\Delta B/m\}.
 \label{L8h}
\end{equation}
The mean in \eqref{L8g} lets us take \(\Delta\) a small constant times
\(1/\log B\) when testing a persistent bias.

\subsection{Repetitions of a conductor}

Fix an odd squarefree \(q\) in the range and specify the colliding
pair at a chosen place over each \(\ell\mid q\). There are
\(B^{o(1)}\) specifications. In the integral basis, consider the
lattice of \(x\in\mathcal O_J\) satisfying the prescribed equalities
between the two conjugates at each of those places. Let the lattice
points in a box of radius \(CB\) span a space of dimension \(r\).
Intersect the lattice with that space and write \(V\) for its
covolume in the space. We have
\begin{equation}
                V\gg q^{\max(0,2r/n-1)}. \label{L8i}
\end{equation}

Indeed form the \(n\)-by-\(r\) matrix of conjugates of a basis of
this intersection. Every maximal minor is \(O_J(V)\) by the fixed
linear map on exterior powers. The nonzero minors form a
Galois-stable collection up to signs, so the square of their product
is a nonzero rational integer. By transitivity each row occurs
in a proportion \(r/n\) of the nonzero minors. At least a proportion
\(2r/n-1\) of them contain \emph{both} colliding rows,
so vanish at the chosen place. The primes are unramified. Comparing
divisibility of the squared product at every \(\ell\mid q\) with
its size proves \eqref{L8i}.

The number of lattice points in the box is \(O(B^r/V)\). To see
this, take \(r\) independent points in it and pack translates of
their fundamental parallelepiped in an enlarged box, one coset at
a time. The number of cosets is its volume divided by \(V\).
For \(q\ge B^{n/2}\), \eqref{L8i} gives \(O(B^{n/2})\) points, including
the case \(r\le n/2\). Each line gives \(\gg B\) such points by
varying the first coordinate in a sufficiently large box. Thus
\begin{equation}
       \#\{\beta:q_\beta=q\}\le B^{n/2-1+o(1)}
                       \qquad(q\ge B^{n/2}). \label{L8j}
\end{equation}
\paragraph{AI assistance and review.}
ChatGPT (OpenAI) assisted with mathematical arguments, literature checks,
exposition, proof review and verification code.

\end{document}